\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,array}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={Erskine's order conjecture for the automorphism group of CD(k,q) holds for odd prime powers q > 3}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frat}{Frat}
\DeclareMathOperator{\AGammaL}{A\Gamma L}
\DeclareMathOperator{\Nb}{Nb}

\title{Erskine's order conjecture for the automorphism group of \texorpdfstring{$CD(k,q)$}{CD(k,q)} holds for odd prime powers \texorpdfstring{$q > 3$}{q > 3}}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove Erskine's 2017 conjecture on the automorphism groups of the Lazebnik--Ustimenko graphs for odd $q > 3$, with its congruence condition on $k$ (the printed conjecture puts it on $q$). Erskine constructed a group $K$ of automorphisms of the connected component $CD(k,q)$ preserving points and lines, and an automorphism exchanging points and lines when $k \not\equiv 3 \pmod 4$. We prove that for every $k \ge 4$ and odd $q > 3$ there are no others: every automorphism preserving points and lines lies in $K$, and none exchanges them when $k \equiv 3 \pmod 4$. The case $k = 3$ was known. So $|\Aut(CD(k,q))|$ is $|K| = e\,q^{m+1}(q-1)^2$ if $k \equiv 3 \pmod 4$ and $2|K|$ otherwise, where $q = p^e$ and $m = k - \lfloor (k-2)/4 \rfloor$. Here $D(k,q)$ is an explicit $q$-regular bipartite graph of large girth, and $CD(k,q)$ has $q^m$ points and $q^m$ lines. This answers Lazebnik and Wang's question on $\Aut(CD(k,q))$ only for odd $q > 3$. Erskine's further claim that the group is regular on $3$-arcs fails over extension fields: in $CD(4,9)$ a nonidentity automorphism fixes an oriented path of three edges vertex by vertex. The proof uses coordinate automorphisms of Cheng, Tang and Wang, the component theory of Lazebnik, Ustimenko, Woldar and Viglione, the O'Nan--Scott theorem and Guralnick's classification of subgroups of prime-power index. Lean states the theorem and checks side lemmas only; programs check finite cases.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

The bipartite graphs $D(k,q)$ of Lazebnik and Ustimenko \cite{LU95} and their components $CD(k,q)$ \cite{LUW95,LUW96} are standard explicit examples of graphs with many edges and no short cycles \cite{LUW95,LW25}. For $k \ge 2$ and $q = p^e$, the points and the lines are two copies of $\mathbb{F}_q^k$, and a point $(p_1, \dots, p_k)$ is adjacent to a line $[l_1, \dots, l_k]$ when $k - 1$ equations hold, each expressing $l_i + p_i$ as a product of two earlier coordinates. For $k = 3$ they are $l_2 + p_2 = p_1 l_1$ and $l_3 + p_3 = p_1 l_2$. For odd $q$ and $k \ge 3$, $D(k,q)$ has $q^{\lfloor (k-2)/4 \rfloor}$ isomorphic components \cite{LUW96}, \cite[Theorem~41]{LW25}, so $CD(k,q)$ has $q^m$ points and $q^m$ lines, where $m = k - \lfloor (k-2)/4 \rfloor$. For such $q$, shifts, scalings and field automorphisms generate a group of order $e\,q^{m+1}(q-1)^2$ of automorphisms preserving points and lines \cite{Ers17}. For odd $q > 3$ we prove that these are all the automorphisms preserving the two parts, and that one can exchange the parts exactly when $k \not\equiv 3 \pmod 4$.

\subsection{Main result}

Let $G = \Aut(CD(k,q))$ and let $G^+ = \Aut^+(CD(k,q))$ be the subgroup preserving the set of points (and hence the set of lines). An element of $G \setminus G^+$ is a \emph{side-swapping automorphism}; we do not assume it is an involution. Let $P$ be the group generated by the coordinate shifts, and let $K \le G^+$ be the group of order $e\,q^{m+1}(q-1)^2$ generated by $P$, the scalings $T \cong (\mathbb{F}_q^*)^2$ and the field automorphism group $\Phi = \Aut(\mathbb{F}_q) \cong C_e$, generated by $z \mapsto z^p$ (Section~\ref{sec:setup}).

\begin{theorem}\label{thm:main}
Let $k \ge 3$ be an integer, let $m = k - \lfloor (k-2)/4 \rfloor$, and let $q = p^e > 3$ be an odd prime power. Then:
\begin{enumerate}
  \item $G^+ = K = P \rtimes (T \rtimes \Phi)$, of order $e\, q^{m+1}(q-1)^2$.
  \item $CD(k,q)$ has an automorphism interchanging points and lines if and only if $k \not\equiv 3 \pmod 4$. When it has one, it has one that is an involution.
  \item Consequently,
  \[
    |\Aut(CD(k,q))| = \begin{cases}
      e\, q^{m+1}(q - 1)^2 & \text{if } k \equiv 3 \pmod 4, \\
      2e\, q^{m+1}(q - 1)^2 & \text{if } k \equiv 0, 1, 2 \pmod 4.
    \end{cases}
  \]
\end{enumerate}
\end{theorem}

For $k = 3$ the theorem was known (Section~\ref{sec:prior}); the new cases are $k \ge 4$.

\begin{remark}[The printed conjecture]\label{rem:typo}
Erskine's Conjecture~7.10 \cite[p.~104]{Ers17}, reproduced as Conjecture~43 of the survey \cite{LW25}, prints the two cases as $q \equiv 3 \pmod 4$ and $q \equiv 0, 1, 2 \pmod 4$, although $q$ is odd. Read literally, it is false: Table~7.1 \cite[p.~105]{Ers17} lists $|\Aut(CD(4,7))| = 2|K|$, and the sentence before the conjecture reads ``no swapping automorphism if $n \equiv 3 \pmod 4$'' ($n = k$). Theorem~\ref{thm:main}(3) reads the condition on $k$. Its last sentence, that in the second case $\Aut(CD(k,q))$ is regular on $3$-arcs (exactly one automorphism takes any oriented path of three edges to any other), holds in our range exactly when $k \not\equiv 3 \pmod 4$ and $q$ is prime (Appendix~\ref{cp:arcs}): in $CD(4,9)$ the map $z \mapsto z^3$ on every coordinate fixes the path $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$ vertex by vertex. Problem~44 of \cite{LW25} asks for $\Aut(CD(k,q))$ for all $q$; Theorem~\ref{thm:main} answers it only for odd $q > 3$. Table~\ref{tab:finite} gives four examples with $q = 3$ or $q = 4$ where the formula fails (Appendix~\ref{cp:small}).
\end{remark}

\subsection{Prior work}\label{sec:prior}

Lazebnik and Ustimenko \cite{LU95} proved that $D(k,q)$ is edge-transitive; the survey \cite[Theorem~25]{LW25} records vertex-transitivity when $k$ or $q$ is even. Lazebnik, Sun and Wang \cite[Section~6.2.3, Proposition~5, p.~125]{LSW17} gave a polarity of $D(k,q)$ for even $k$, an automorphism of order two exchanging points and lines, recorded again in \cite[Proposition~5]{LW25}; Part~(2) of our proof uses it. Ustimenko \cite{Ust07} constructed a group acting regularly on the edges of $D(n,K)$ \cite[Proposition~4.4(iii), p.~224 of the original edition]{Ust07} and described the component $CD(n,K)$ as a coset incidence graph of the group generated by root transformations \cite[unnumbered Proposition~(i) before Lemma~4.7, p.~227 of the original edition]{Ust07}. Our shift group $P$ plays this role on the component; the commutator and characteristic-subgroup arguments of Sections~\ref{sec:setup} and~\ref{sec:proof} are new. The components and their invariants are due to Lazebnik, Ustimenko and Woldar \cite{LUW95,LUW96}, and Lazebnik and Viglione proved the vanishing criterion for membership in the component for $q > 4$ \cite[Lemma~1]{LV04} and counted the components for every $q$ \cite[Theorems~1--2]{LV04}; we use these results in the form of \cite[Theorems~34, 35, 40 and~41]{LW25}.

For $k = 3$, Lazebnik and Viglione \cite[Theorem~1]{LV02} proved that the Wenger graph $W_2(q) \cong D(3,q)$ (written $G_2(q)$ there) is semisymmetric for odd $q$, that is, edge-transitive but not vertex-transitive, and vertex-transitive for even $q$; the paragraph after \cite[Theorem~1]{LV02} identifies $W_2(3)$ with the Gray graph, using the uniqueness theorem of Malni\v{c}, Maru\v{s}i\v{c} and Wang \cite{MMW04}. As recorded in \cite[Section~4.4.2, p.~21]{LW25}, Viglione's thesis \cite{Vig02} describes the full automorphism groups of $W_1(q) \cong D(2,q)$ and $W_2(q) \cong D(3,q)$. Cara, Rottey and Van de Voorde \cite[Theorem~3.10 and Corollary~5.2]{CRV14} determined $\Aut(W_n(q))$ in a range including $W_2(q)$ for odd $q \ge 5$, of order $e\,q^4(q-1)^2$. This is Theorem~\ref{thm:main} for $k = 3$.

For odd $q$, Erskine \cite[Theorem~7.1, p.~89]{Ers17} constructed a group of order $q^{m+1}(q-1)^2$ of automorphisms of $CD(k,q)$ preserving points and lines, and adding the field automorphisms gives $K$, of order $e\,q^{m+1}(q-1)^2$ \cite[Section~7.2.5, p.~103]{Ers17}. Erskine states these orders without restricting $q$, and they fail for $q = 4$: the components are then smaller \cite[Theorem~1(ii)]{LV04}, and $CD(4,4)$ has a side-preserving group of order $9{,}216$ (Table~\ref{tab:finite}, as in Table~7.1 \cite[p.~105]{Ers17}), not $e\,q^{m+1}(q-1)^2 = 18{,}432$. Separately, Erskine proved that $D(k,q)$ is vertex-transitive for every $q$ when $k \not\equiv 3 \pmod 4$ \cite[Theorem~7.4, p.~98]{Ers17}; for odd $q$, an automorphism exchanging points and lines then doubles the order of $K$ \cite[Section~7.2.5]{Ers17}. Erskine proved transitivity on $3$-paths starting at a point \cite[Theorem~7.8]{Ers17}; as recorded in \cite[the paragraph after Theorem~25]{LW25}, transitivity on $3$-paths was also stated explicitly by Terlep and Williford \cite{TW12} and by Sun \cite{Sun17}. Erskine computed $|\Aut(CD(k,q))|$ for small $(k,q)$ \cite[Table~7.1, p.~105]{Ers17} and conjectured the order formula \cite[Conjecture~7.10]{Ers17}. Theorem~\ref{thm:main} adds the upper bound $G^+ \le K$ and the nonexistence of side-swapping automorphisms for $k \equiv 3 \pmod 4$.

Cheng, Tang and Wang \cite{CTW17} introduced the graphs $\Gamma(\Omega, q)$ on prefix-closed sets of binary strings, which include $D(k,q)$, with binary-string formulas for multiplicative automorphisms \cite[Lemma~1]{CTW17} and additive automorphisms $\theta_{x,\alpha}$ \cite[Lemma~2]{CTW17}. On $D(k,q)$ the multiplicative automorphisms go back to \cite{FLSUW95,LUW96} and additive ones to Lazebnik and Ustimenko \cite{LU95}, as Zhang, Cheng, Tang and Xu note when restating the lemmas \cite[Section~III, Lemmas~1--2]{ZCTX26}. Cheng, Zhang, Tang and Xu \cite{CZTX26} combine known automorphisms to lift cycles. Our commutator calculations rest on these automorphisms; none of these works determines $\Aut(CD(k,q))$ for $k \ge 4$. The proof also uses the O'Nan--Scott theorem \cite{LPS88} and Guralnick's classification \cite[Theorem~1]{Gur83} (see also \cite[proof of Lemma~6]{BS20}).

\subsection{Proof overview}

Points with equal first coordinates form a \emph{first-coordinate class}, and likewise for lines. The proof has three steps.
\begin{enumerate}
  \item Every automorphism preserving points and lines permutes the first-coordinate classes (Sections~\ref{sec:blocks}--\ref{sec:prim}). Otherwise a coarsest block system with more than one part has blocks strictly inside these classes and gives a primitive quotient group of prime-power degree. The O'Nan--Scott theorem and Guralnick's classification leave three types, each ruled out by comparing the quotient graph with the small abelian quotient $Q/[Q,Q]$ of Lemma~\ref{lem:comm}.
  \item Let $h$ preserve points and lines. Composing $h$ with an element of $K$, we may assume that $h$ fixes the base path $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$ vertex by vertex. By step~1, $h$ induces two permutations $\alpha, \beta$ of $\mathbb{F}_q$, of the first coordinates of points and of lines. Conjugation by $h$ acts on the abelianization of $P_2 = [P,P]$ through $\alpha$ and $\beta$, and the explicit commutators of Lemma~\ref{lem:comm}(3) force $\alpha$ and $\beta$ to be the same field automorphism; then $h$ is that field automorphism (Section~\ref{sec:proof}).
  \item For $k \equiv 3 \pmod 4$, a side-swapping automorphism would normalize $P$ and exchange the two factors of the scalings $T$. The center of $P$ is a copy of $\mathbb{F}_q$ on which $T$ acts through a character that this exchange cannot preserve when $q$ is odd and $q > 3$ (Section~\ref{sec:proof}).
\end{enumerate}

\section{Coordinates, the group \texorpdfstring{$K$}{K}, and commutators}\label{sec:setup}

Following \cite{CTW17,ZCTX26}, we index coordinates by binary strings. For $k \ge 3$ set $a = \lceil (k-2)/2 \rceil$, $b = \lfloor (k-2)/2 \rfloor$, and
\[
  \Omega_{a,b} = \{\eta\} \cup \{0, 01, 010, \dots \text{ of length } \le a\} \cup \{1, 10, 101, \dots \text{ of length } \le b\},
\]
where $\eta$ is the empty string. The \emph{$0$-branch} and the \emph{$1$-branch} consist of the nonempty strings beginning with $0$ and with $1$, respectively. We write $r_\gamma$ and $l_\gamma$ for the coordinates of a point $r$ and a line $l$; the coordinates $p_1, p_2, \dots$ of a point correspond to the strings as
\[
  1, 2, 3, 4, 5, 6, 7, 8, \dots \;\longleftrightarrow\; *, \eta, 0, 1, 01, 10, 010, 101, \dots,
\]
in general $p_{4s-1}, p_{4s}, p_{4s+1}, p_{4s+2} \leftrightarrow (01)^{s-1}0, (10)^{s-1}1, (01)^s, (10)^s$ for $s \ge 1$, and likewise for lines. Thus points and lines are vectors indexed by $\{*\} \cup \Omega_{a,b}$, and a point $r$ is adjacent to a line $l$ in $D(k,q) = \Gamma(\Omega_{a,b}, q)$ if and only if
\begin{equation}\label{eq:inc}
  l_\eta + r_\eta = l_* r_*, \qquad
  l_{\beta 0} + r_{\beta 0} = r_* l_\beta \;\;(\beta 0 \in \Omega_{a,b}), \qquad
  l_{\beta 1} + r_{\beta 1} = l_* r_\beta \;\;(\beta 1 \in \Omega_{a,b}).
\end{equation}
Given a vertex and a first coordinate, \eqref{eq:inc} determines the other coordinates of a neighbor one string at a time, so each vertex has exactly one neighbor with each first coordinate. $D(k,q)$ has no $4$-cycle (Appendix~\ref{cp:c4}).

For odd $q$, the component $C = CD(k,q) = (\mathcal{P}, \mathcal{L}, E)$ containing the zero point $(0)$ and the zero line $[0]$ is the common zero set of the $\lfloor (k-2)/4 \rfloor$ component invariants $a_2, \dots, a_t$ ($t = \lfloor (k+2)/4 \rfloor$): the invariants are constant along edges \cite[Theorem~34]{LW25}, vanish on $C$ \cite[Theorem~35]{LW25}, and every vertex where they vanish lies in $C$ \cite[Theorem~40]{LW25}, a result the survey credits to \cite{LUW96} and \cite[Lemma~1]{LV04} (for $k \le 5$ the graph is connected and there are no invariants); the number of components is $q^{t-1}$ \cite[Theorem~41]{LW25}, \cite[Theorem~2]{LV04}. In our coordinates, for $1 \le s \le t - 1$,
\begin{equation}\label{eq:invar}
  a_{s+1}(r) = (-1)^{s+1}\bigl(r_{(01)^s} - r_{(10)^s}\bigr) + Q^{(R)}_s(r), \qquad
  a_{s+1}(l) = (-1)^{s}\bigl(l_{(01)^s} - l_{(10)^s}\bigr) + Q^{(L)}_s(l),
\end{equation}
with $Q^{(R)}_s, Q^{(L)}_s$ quadratic in $r_*$, $l_*$ and coordinates of length $< 2s$. Thus $|\mathcal{P}| = |\mathcal{L}| = q^m$ and $|E| = q^{m+1}$. For $r \ge 1$, deleting the last coordinate maps points to points and lines to lines and gives an isomorphism $CD(4r+2, q) \cong CD(4r+1, q)$ \cite[Proposition~5.1, p.~278, and Corollary~5.1, p.~282]{LUW96}.

Three families of automorphisms preserving points and lines stabilize $C$:
\begin{enumerate}
  \item \emph{Shifts $t_{0,x}, t_{1,y}$ ($x, y \in \mathbb{F}_q$)}, affine maps given in Appendix~\ref{app:lemma2}: $t_{0,x}$ fixes $[0]$, sends $r_* \mapsto r_* + x$ and fixes $l_*$; $t_{1,y}$ fixes $(0)$, sends $l_* \mapsto l_* + y$ and fixes $r_*$. Set $P := \langle t_{0,x}, t_{1,y} : x, y \in \mathbb{F}_q \rangle$.
  \item \emph{Scalings $T = \{m_{a,b} : a, b \in \mathbb{F}_q^*\} \cong (\mathbb{F}_q^*)^2$} \cite[Lemma~1]{CTW17}: $m_{a,b}$ sends $r_* \mapsto a r_*$, $l_* \mapsto b l_*$, and multiplies $r_\gamma$ and $l_\gamma$ by $a^{1+n_0(\gamma)} b^{1+n_1(\gamma)}$, where $n_0(\gamma), n_1(\gamma)$ count the zeros and ones in $\gamma$. It preserves \eqref{eq:inc} and multiplies $a_{s+1}$ by $a^{s+1}b^{s+1}$, so it stabilizes $C$.
  \item \emph{The field automorphism group $\Phi = \langle \sigma \rangle \cong C_e$}, where $\sigma$ applies $z \mapsto z^p$ to every coordinate. It stabilizes $C$, and $\sigma t_{0,x} \sigma^{-1} = t_{0,x^p}$, $\sigma t_{1,y} \sigma^{-1} = t_{1,y^p}$, $\sigma m_{a,b} \sigma^{-1} = m_{a^p,b^p}$.
\end{enumerate}
Set $K := \langle P, T, \Phi \rangle$. Define $P_2 := \{g \in P : g \text{ fixes the first coordinate of every vertex}\}$, $Q := \{g \in P : g \text{ fixes } l_* \text{ on every line}\}$ and $Q' := \{g \in P : g \text{ fixes } r_* \text{ on every point}\}$. Every element of $P$ adds constants to $r_*$ and $l_*$, so $P_2$, $Q$ and $Q'$ are normal in $P$; also $Q = \langle t_{0,x} \rangle P_2$ and $Q' = \langle t_{1,y} \rangle P_2$.

We use repeatedly:

\smallskip
\noindent\textbf{(R)} \emph{An automorphism of $C$ that fixes one vertex and maps every vertex to a vertex with the same first coordinate is the identity.} Indeed, the neighbors of a fixed vertex have distinct first coordinates, so each is fixed; use connectivity.

\begin{lemma}[Properties of $K$]\label{lem:K}
Let $k \ge 3$ and let $q$ be an odd prime power.
\begin{enumerate}
  \item \emph{Edges.} $P$ acts regularly on $E(C)$, so $|P| = q^{m+1}$; $K = P \rtimes (T \rtimes \Phi)$ and $|K| = e\,q^{m+1}(q-1)^2$.
  \item \emph{Vertices.} $Q$ acts regularly on $\mathcal{P}$ and $Q'$ on $\mathcal{L}$, each of order $q^m$. $P_2$ has order $q^{m-1}$ and acts regularly on each first-coordinate class of points and on each first-coordinate class of lines.
  \item \emph{Scalings.} $m_{a,b} t_{0,x} m_{a,b}^{-1} = t_{0,ax}$ and $m_{a,b} t_{1,y} m_{a,b}^{-1} = t_{1,by}$.
  \item \emph{Neighborhoods.} The stabilizer of the zero point in $K$ induces a group containing $\AGammaL(1,q)$ on its $q$ neighbors.
  \item \emph{Paths.} $K$ is transitive on oriented paths $l^{(1)} \sim r^{(1)} \sim l^{(2)} \sim r^{(2)}$ of length three starting at a line, and the elements of $K$ fixing such a path vertex by vertex form a conjugate of $\Phi$. Hence $K$ acts regularly on these paths if and only if $q$ is prime.
  \item \emph{Generation.} $Q$ is generated by the conjugates of the shifts $t_{0,x}$ by the shifts $t_{1,y}$ ($x, y \in \mathbb{F}_q$).
\end{enumerate}
\end{lemma}

The proof, using (R), is in Appendix~\ref{app:K}.

The next lemma collects the commutator calculations. Parts (2) and (4) feed the block argument of Sections~\ref{sec:blocks}--\ref{sec:prim}; part (3) constrains the permutations of $\mathbb{F}_q$ in Section~\ref{sec:proof}.

\begin{lemma}[Commutator structure of $P$, $P_2$, $Q$, and $Q'$]\label{lem:comm}
Let $q = p^e$ be an odd prime power and $k \ge 3$. We write $[g,h] = ghg^{-1}h^{-1}$.
\begin{enumerate}
  \item On the lines with $l_* = 0$, $t_{0,x}$ acts linearly as $I + T_{0,x}$, where $T_{0,x}$ raises string length (Appendix~\ref{app:ab}). On the points with $r_* = 0$, $t_{1,y}$ acts as $I + T_{1,y}$, with the formulas obtained by exchanging the digits $0 \leftrightarrow 1$ (Appendix~\ref{app:lemma2}).
  \item Let $P_2^{(d)} := \{g \in P_2 : g([0])_\gamma = 0 \text{ for all } \gamma \in \Omega_{a,b} \text{ with } |\gamma| < d\}$. Then $P_2^{(d)}$ is the set of $g \in P_2$ fixing every coordinate of length $< d$ on $C$, $[P_2^{(d_1)}, P_2^{(d_2)}] \le P_2^{(d_1 + d_2 + 2)}$, and $[P_2, P_2] = \Frat(P_2) = P_2^{(3)}$, where $\Frat$ is the Frattini subgroup. The elementary abelian $p$-group $P_2/P_2^{(3)}$ has order $q^2, q^3, q^4$ for $k = 3, 4, \ge 5$, respectively.
  \item Let $\tau(x,y) := [t_{0,-x}, t_{1,y}] \in P_2$. Then $P_2 = [P, P] = \langle \tau(x,y) : x, y \in \mathbb{F}_q \rangle$, and there is a group isomorphism $\varphi : P_2 / P_2^{(3)} \to \mathbb{F}_q^d$ ($d = 2, 3, 4$ for $k = 3, 4, \ge 5$), computed from the coordinates of $g([0])$ of length at most $2$ (Appendix~\ref{app:ab}), with $\varphi(\tau(x,y)) = (-xy, x^2 y, -x y^2, \tfrac{1}{2} x^2 y^2)$ (truncated to $d$ entries).
  \item For every $g \in P_2^{(d)}$, with $v_g = g([0])$, we have $[t_{0,x}, g]([0]) \equiv T_{0,x}(v_g)$ and $[t_{1,y}, g]((0)) \equiv T_{1,y}(g((0)))$ modulo coordinates of length $\ge d+2$. Consequently $|Q/[Q,Q]| = q^2$ for $k = 3$ and $q^3$ for $k \ge 4$, while $|Q'/[Q',Q']| = q^3$ for all $k \ge 3$. For $k \ge 4$, $CD(k,q)/[Q,Q]$ is isomorphic to $\Gamma(\{\eta, 1\}, q)$, which is the graph $D(3,q)$ (isomorphic to $W_2(q)$) with points and lines exchanged, via $(r_*, r_\eta, r_1) \leftrightarrow (l_*, l_\eta, l_0)$ and $(l_*, l_\eta, l_1) \leftrightarrow (r_*, r_\eta, r_0)$; for all $k \ge 3$, $CD(k,q)/[Q',Q']$ is isomorphic to $\Gamma(\{\eta, 0\}, q) = D(3,q)$ and to $W_2(q)$.
\end{enumerate}
\end{lemma}

Appendix~\ref{app:lemma2} gives the proof. In outline: by (R), $g \in P_2$ is determined by $g([0])$ and is the restriction to $C$ of a product of the automorphisms $\theta_{c,\alpha}$ of \cite{CTW17}, chosen one string length at a time. On lines with $l_* = 0$, the lift of $g \in P_2^{(d)}$ is $l \mapsto (I + N)l + v$, with $v = g([0])$ zero below length $d$ and $N$ raising length by at least $d + 2$. So commutators of $P_2^{(d_1)}$ and $P_2^{(d_2)}$ lie in $P_2^{(d_1 + d_2 + 2)}$ with leading term $N_1 v_2 - N_2 v_1$, which for leading terms $x e_\alpha$, $y e_\beta$ is $xy(e_{\alpha 01 \beta} - e_{\alpha 10 \beta} - e_{\beta 01 \alpha} + e_{\beta 10 \alpha})$. Pairing $\eta$ with $(01)^{s-1}0$ or $(10)^{s-1}1$ gives $2xy\,e_{(01)^s 0}$ and $-2xy\,e_{(10)^s 1}$ at grade $2s + 1$ ($p$ odd); pairing $0$ with $(10)^{s-2}1$ gives $-xy(e_{(01)^s} + e_{(10)^s})$ at grade $2s \ge 4$, the diagonal the invariant $a_{s+1}$ allows. These span every grade from $3$ on, so $[P_2, P_2] = P_2^{(3)}$ (part~(2)), and $\varphi$ reads grades $0$--$2$ (part~(3)). Commuting with $t_{0,x}$ applies its length-raising part $T_{0,x}$ (part~(1)) to the leading term (part~(4)). Its image never contains $\eta$ and $1$, so $(r_*, r_\eta, r_1)$ survive modulo $[Q,Q]$ and give the quotient $\Gamma(\{\eta, 1\}, q)$.

\section{Block systems, free action, and Burnside rigidity}\label{sec:blocks}

For a permutation group $H$ on a set $X$, a \emph{block} is a subset $B \subseteq X$ such that every $h \in H$ maps $B$ onto $B$ or onto a set disjoint from $B$. The images of a block form a \emph{block system}: a partition of $X$ whose parts $H$ permutes.

\begin{lemma}[Blocks of $K$]\label{lem:blocks}
Every block $B \subsetneq \mathcal{P}$ for the action of $K$ on points that contains $(0)$ satisfies $B \subseteq \{r \in \mathcal{P} : r_* = 0\}$. Likewise, every block $B' \subsetneq \mathcal{L}$ for the action of $K$ on lines that contains $[0]$ satisfies $B' \subseteq \{l \in \mathcal{L} : l_* = 0\}$.
\end{lemma}

The proof, via the action of $T$ on $P/[P,P]$, is in Appendix~\ref{cp:blocks}.

If $\mathcal{B}$ is a coarsest block system with more than one part, then $H$ acts \emph{primitively} on the parts of $\mathcal{B}$: it preserves no partition of them other than the two trivial ones. We write $\Nb(v)$ for the set of neighbors of a vertex $v$ of $C$, and $\Nb_{\Gamma'}(v')$ for neighbors in a quotient graph $\Gamma'$.

\begin{lemma}[Free action and no-$4$-cycle quotient]\label{lem:free}
Suppose $G^+$ does not preserve the first-coordinate classes of points. Let $\mathcal{B}$ be a coarsest block system for $G^+$ on $\mathcal{P}$ with more than one part, let $B \in \mathcal{B}$ contain $(0)$, and let $N := G^+_{(\mathcal{B})}$ be the kernel of the action on $\mathcal{B}$, a normal subgroup of $G^+$. Then:
\begin{enumerate}
  \item $B \subsetneq \{r_* = 0\}$, so $|B| < q^{m-1}$, and $\mathcal{G} := G^+/N$ acts faithfully and primitively on $\mathcal{B}$, of odd prime-power degree $p^M = q^m/|B| > q$.
  \item $N$ acts freely on $\mathcal{P}$ and on $\mathcal{L}$. The quotient $\Gamma' := CD(k,q)/N = (\mathcal{P}', \mathcal{L}', E')$ is a connected $q$-regular bipartite graph, $C \to \Gamma'$ is a covering, the $N$-orbits on $\mathcal{P}$ lie inside blocks of $\mathcal{B}$, and $\mathcal{G}$ acts faithfully on $\mathcal{P}'$. We write $0_P$ and $0_L$ for the images of $(0)$ and $[0]$ in $\Gamma'$.
  \item $\Gamma'$ has no $4$-cycle.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{cp:freeproof}: neighbors of a line lie in distinct blocks, and the $2$-transitivity of Lemma~\ref{lem:K}(4) leaves a locally trivial case, where $N$ acts freely, and a locally transitive case, which forces $P_2 \le \Stab_P(B)$.

\begin{lemma}[Burnside fixed-point rigidity]\label{lem:burnside}
Let $X$ be a finite set of size $q - 1$ ($q \ge 2$ a prime power). Suppose $\sigma : (\mathbb{F}_q, +) \to \Sym(X)$ is a homomorphism and there exist $\mu_a \in \Sym(X)$ ($a \in \mathbb{F}_q^*$) with $\mu_a \sigma(x) \mu_a^{-1} = \sigma(ax)$ for all $a \in \mathbb{F}_q^*, x \in \mathbb{F}_q$. Then $\sigma(\mathbb{F}_q) = \{1\}$.
\end{lemma}

The proof, by Burnside's orbit-counting lemma, is in Appendix~\ref{cp:burnside}.

\section{Elimination of primitive quotients}\label{sec:prim}

Suppose $G^+$ does not preserve the first-coordinate classes of points, and keep $\mathcal{B}, B, N, \mathcal{G}, \Gamma'$ from Lemma~\ref{lem:free}. Because its degree $p^M$ is a prime power, the O'Nan--Scott theorem \cite{LPS88} leaves three possibilities for the primitive group $\mathcal{G}$: it is of affine type, almost simple (socle $W = S$ nonabelian simple), or of product action type (socle $W = S^r$, $r \ge 2$). The other types (diagonal, twisted wreath and holomorph) have degree a positive power of $|S|$, which has at least three prime divisors, so it is not a prime power \cite{LPS88}.

\begin{lemma}[Elimination of affine type]\label{lem:ha}
$\mathcal{G}$ is not of affine type.
\end{lemma}

The proof is in Appendix~\ref{cp:haproof}; let $V$ be the socle. If $V_{0_L} = 1$, the scalings give a contradiction; otherwise Lemma~\ref{lem:burnside} shows that the image of $Q$ is $V$, so $|V| \le |Q/[Q,Q]| \le q^3$; then $|V| = q^3$, $\Gamma' \cong \Gamma(\{\eta, 1\}, q)$ by Lemma~\ref{lem:comm}(4), and the points at distance at least $6$ from $0_P$ span a one-dimensional subspace of $V$ invariant under the point stabilizer, contradicting irreducibility.

\begin{lemma}[Elimination of almost simple and product action types]\label{lem:aspa}
$\mathcal{G}$ is not of almost simple or product action type.
\end{lemma}

The proof is in Appendix~\ref{cp:aspaproof}. By Guralnick's classification, the point stabilizer in the socle $W = S^r$ has no subgroup of index $q$, so it fixes the neighbors of $0_P$. Its overgroups then identify $\Gamma'$ with the incidence graph of a Hamming space $\widetilde{\Delta}^{\mathbb{F}_q}$ with $|\widetilde{\Delta}| = q$, on which the image of $Q$ is abelian and transitive by Lemma~\ref{lem:burnside}. Hence $q^q \le |Q/[Q,Q]| \le q^3$, impossible for $q > 3$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\textbf{Part (1): $\Aut^+(CD(k,q)) = K$.}
By Lemmas~\ref{lem:free}, \ref{lem:ha}, and \ref{lem:aspa}, $G^+$ preserves the first-coordinate classes of points. The same argument on lines (using $|Q'/[Q',Q']| = q^3$ and $CD(k,q)/[Q',Q'] \cong W_2(q)$ for all $k \ge 3$, Lemma~\ref{lem:comm}(4)) shows that $G^+$ preserves the first-coordinate classes of lines. Let $\rho : G^+ \to \Sym(\mathbb{F}_q) \times \Sym(\mathbb{F}_q)$ record the action on the two sets of classes. Elements of $\ker(\rho)$ fix the first coordinate of every vertex, so by (R) $\ker(\rho)$ acts freely on $\{r_* = 0\}$, a set of size $q^{m-1}$; since $P_2 \le \ker(\rho)$ has order $q^{m-1}$, $\ker(\rho) = P_2 \trianglelefteq G^+$.

Let $h \in G^+$. By Lemma~\ref{lem:K}(5), after multiplying $h$ by an element of $K$ we may assume $h$ fixes $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$. Write $\rho(h) = (\alpha, \beta)$; then $\alpha(0) = \beta(0) = 0$ and $\alpha(1) = \beta(1) = 1$. Set $\tilde{\tau}(x,y) := \tau(-x, y) = [t_{0,x}, t_{1,y}] \in P_2$. As in the proof of Lemma~\ref{lem:free}(3) (Appendix~\ref{cp:free3}), $\tilde{\tau}(x,y)((0))$ is the endpoint of the unique walk from $(0)$ of length four whose vertices have first coordinates $(0, 0, x, y, 0)$. Applying $h$ sends this walk to the walk from $(0)$ with first coordinates $(0, 0, \alpha(x), \beta(y), 0)$, whose endpoint is $\tilde{\tau}(\alpha(x), \beta(y))((0))$. By regularity of $P_2$ on $\{r_* = 0\}$,
\[
  h \tilde{\tau}(x,y) h^{-1} = \tilde{\tau}(\alpha(x), \beta(y)) \qquad (\forall x, y \in \mathbb{F}_q).
\]
Thus conjugation by $h$ induces an $\mathbb{F}_p$-linear automorphism $L$ of $P_2/P_2^{(3)}$ with $L(\varphi(\tilde{\tau}(x,y))) = \varphi(\tilde{\tau}(\alpha(x), \beta(y)))$, where $\varphi(\tilde{\tau}(x,y)) = (xy, x^2 y, x y^2, \tfrac{1}{2} x^2 y^2)$ (truncated to $d \in \{2,3,4\}$ entries by Lemma~\ref{lem:comm}(3)).

Setting $y = 1$ (with $\beta(1) = 1$), since every $\mathbb{F}_p$-linear map $\mathbb{F}_q \to \mathbb{F}_q$ has the form $\sum_{r=0}^{e-1} c_r z^{p^r}$, both $\alpha(x)$ and $\alpha(x)^2$ lie in $\mathcal{S} := \operatorname{span}_{\mathbb{F}_q}\{x^{p^r}, x^{2p^r} : 0 \le r < e\} \subseteq \mathbb{F}_q[x]/(x^q - x)$. Comparing base-$p$ digit sums of the exponents in $\alpha(x)^2$ (Appendix~\ref{cp:monomial}) forces $\alpha(x) = x^{p^i}$ for some $0 \le i < e$.

Comparing coefficients in the first coordinate of $L(\varphi(\tilde{\tau}(x,y))) = \varphi(\tilde{\tau}(x^{p^i}, \beta(y)))$ then gives $\beta(y) = y^{p^i}$ (Appendix~\ref{cp:coeff}). Hence $\rho(h) = \rho(\sigma^i)$, so $\sigma^{-i} h \in \ker(\rho) = P_2$ fixes $(0)$, forcing $h = \sigma^i \in \Phi \le K$. Therefore $G^+ = K$.

\textbf{Part (2): side-swapping automorphisms.}
For $k \equiv 0, 1, 2 \pmod 4$, the polarity $\phi$ of Lazebnik, Sun and Wang \cite[Section~6.2.3, Proposition~5]{LSW17} (see also \cite[Proposition~5]{LW25}) for even $k$, transferred to $k = 4r+1$ through $CD(4r+1, q) \cong CD(4r+2, q)$, is an involutory side-swapping automorphism of $CD(k,q)$ (Appendix~\ref{cp:invol}; compare \cite[Theorem~7.4]{Ers17}), so $[G : G^+] = 2$.

Now let $k = 4r + 3$ ($r \ge 0$) and suppose for contradiction that $\pi \in G \setminus G^+$. By edge-transitivity of $G^+ = K$, we may assume $\pi$ exchanges $(0)$ and $[0]$. Then $\pi$ normalizes $P = O_p(K)$, and there is $s \in \{0, \dots, e-1\}$ with $\pi m_{u,v} \pi^{-1} = m_{v^{p^s}, u^{p^s}}$ for all $u, v \in \mathbb{F}_q^*$ (Appendix~\ref{cp:piT}).
\emph{Center $Z(P)$ and the weight contradiction.} For $k = 4r + 3$ the two branches of $\Omega_{a,b}$ have maximal lengths $2r+1$ and $2r$, and the unique string of maximal length is $\gamma_{\max} = (01)^r 0$. The center of $P$ is $Z(P) = \{\theta_{c, \gamma_{\max}} : c \in \mathbb{F}_q\} \cong (\mathbb{F}_q, +)$, where $\theta_{c,\gamma_{\max}}$ (Appendix~\ref{app:lemma2}) changes only the coordinates $r_{\gamma_{\max}}$ and $l_{\gamma_{\max}}$ (Appendix~\ref{cp:center}).
 The scaling $m_{u,v}$ multiplies the coordinate $\gamma_{\max}$ by $\chi(u,v) = u^{r+2} v^{r+1}$, since $\gamma_{\max}$ has $r+1$ zeros and $r$ ones. Since $\gcd(r+2, r+1) = 1$, $\chi$ maps onto $\mathbb{F}_q^*$, so conjugation by $\pi$ twists $\chi$ by some power $p^z$ ($0 \le z < e$): $\chi(v^{p^s}, u^{p^s}) = \chi(u,v)^{p^z}$ for all $u, v$, that is,
  \[
    (r + 1) p^s \equiv (r + 2) p^z \pmod{q - 1}, \qquad
    (r + 2) p^s \equiv (r + 1) p^z \pmod{q - 1}.
  \]
  Subtracting the first congruence from the second gives $p^s + p^z \equiv 0 \pmod{q - 1}$. Setting $d = |s - z| \in \{0, \dots, e-1\}$ and dividing by $p^{\min(s,z)}$ (a unit modulo $q-1$) gives $(q - 1) \mid (p^d + 1)$. For odd $q = p^e > 3$ and $d \le e - 1$, $p^d + 1 \le p^{e-1} + 1 < p^e - 1 = q - 1$ (since $p^{e-1}(p - 1) > 2$), a contradiction.

Part~(3) follows from Parts~(1) and~(2).
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

Theorem~\ref{thm:main} rests on the written proof; machine checks cover side results and finite instances only (Appendix~\ref{app:verif}). Lean~4 states Theorem~\ref{thm:main} without proving it and proves side lemmas. A Python script checks parts of Lemma~\ref{lem:comm} for small $(k,q)$. A C++ program computes $|\Aut(CD(k,q))|$ for $21$ pairs; the $20$ that are rows of Erskine's Table~7.1 agree with it (Table~\ref{tab:finite}). The bundle's README gives the commands.

\begin{appendices}

\section{Proof of Lemma~\ref{lem:K}}\label{app:K}

\begin{proof}[Proof of Lemma~\ref{lem:K}]
(1) The subgroups $\{t_{0,x}\}$ and $\{t_{1,y}\}$ move the base edge $e_0 = \{(0), [0]\}$ to every edge at $[0]$ and at $(0)$, respectively; by connectivity of $C$, $P$ is transitive on $E(C)$. If $g \in P$ fixes an edge, the constants it adds to $r_*$ and $l_*$ vanish, so $g = 1$ by (R). Hence $|P| = |E(C)| = q^{m+1}$. By (3) and the formulas for $\sigma$, $T$ and $\Phi$ normalize $P$, so $K = P(T\Phi)$. The group $T\Phi = T \rtimes \Phi$ fixes $e_0$, so $P \cap T\Phi = 1$; and $m_{a,b}\sigma^s$ is trivial only if $a = b = 1$ (look at $r_*$ and $l_*$) and $s = 0$ (look at a point whose first coordinate generates $\mathbb{F}_q$). Thus $|K| = e\,q^{m+1}(q-1)^2$.

(2) $Q$ is the kernel of the surjection $P \to \mathbb{F}_q$ recording the constant added to $l_*$ (surjective because of the $t_{1,y}$), so $|Q| = q^m = |\mathcal{P}|$. An element of $Q$ fixing a point adds $0$ to $r_*$ and to $l_*$, so it is trivial by (R). Hence $Q$ acts freely on the $q^m$ points, that is, regularly. The same argument applies to $Q'$ on $\mathcal{L}$. $P_2$ is the kernel of the surjection $P \to \mathbb{F}_q^2$ recording the two constants, so $|P_2| = q^{m-1}$; it preserves each first-coordinate class, which has $q^m/q$ elements because $t_{0,x}$ permutes the point classes transitively (and $t_{1,y}$ the line classes), and it acts freely by (R).

(3) Let $g = m_{a,b} t_{0,x} m_{a,b}^{-1}$ and $h = t_{0,ax}$. Both fix $[0]$, add $ax$ to $r_*$ and fix $l_*$, so $h^{-1}g$ fixes $[0]$ and the first coordinate of every vertex, and $h^{-1}g = 1$ by (R). The second identity is the same.

(4) The neighbors of $(0)$ are the lines $t_{1,y}([0])$, with $l_* = y$. On these first coordinates $t_{1,y'}$ acts as $y \mapsto y + y'$, $m_{1,b}$ as $y \mapsto by$, and $\sigma$ as $y \mapsto y^p$; all three fix $(0)$.

(5) Given $l^{(1)} \sim r^{(1)} \sim l^{(2)} \sim r^{(2)}$, an element of $P$ carries the edge $(r^{(1)}, l^{(2)})$ to $((0), [0])$, sending $l^{(1)}$ to $[b_0, 0, \dots, 0]$ and $r^{(2)}$ to $(a_0, 0, \dots, 0)$ with $a_0, b_0 \in \mathbb{F}_q^*$; then $m_{a_0^{-1}, b_0^{-1}}$ carries the path to $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$. An element of $K$ fixing this path fixes $e_0$, so by (1) lies in $T \rtimes \Phi$, and $m_{a,b}\sigma^s$ fixes it exactly when $a = b = 1$. So the stabilizer of the base path is $\Phi$, of order $e$.

(6) Let $H$ be the subgroup on the right; it lies in $Q$ because $Q \trianglelefteq P$. It is normalized by $B = \{t_{1,y}\}$, so $HB$ is a subgroup containing $\{t_{0,x}\}$ and $B$, hence $HB = P$. Since $H \cap B \le Q \cap B = 1$, $|H| = |P|/q = q^m = |Q|$.
\end{proof}

\section{Proof of Lemma~\ref{lem:comm}}\label{app:lemma2}

The equality $P_2 = [P,P] = \langle \tau(x,y) \rangle$ has a direct proof: $A = \{t_{0,x}\}$ and $B = \{t_{1,y}\}$ are abelian and generate $P$, so $[A,B] = \langle \tau(x,y) \rangle$ is normalized by $A$ and $B$ (via $a_2[a_1,b]a_2^{-1} = [a_2 a_1, b][a_2,b]^{-1}$ and symmetrically for $B$); hence $[A,B] \trianglelefteq P$ and $P/[A,B]$ is abelian of order at most $|A||B| = q^2 = |P/P_2|$, forcing $[A,B] = [P,P] = P_2$. The rest of this appendix derives parts (1)--(4) from \eqref{eq:inc} and the automorphisms $\theta_{x,\alpha}$ of \cite[Lemma~2]{CTW17}.

\subsection{The shifts \texorpdfstring{$t_{0,x}$}{t0,x} and \texorpdfstring{$t_{1,y}$}{t1,y}}

For $x \in \mathbb{F}_q$, $t_{0,x}$ is the affine map with $l'_* = l_*$, $r'_* = r_* + x$, $l'_\eta = l_\eta + x l_*$, $r'_\eta = r_\eta$, $l'_0 = l_0 + 2x l_\eta + x^2 l_*$, $r'_0 = r_0 + x r_\eta$, and for $s \ge 1$ (retaining only strings in $\Omega$)
\begin{equation}\label{eq:t0}
  \begin{aligned}
  l'_{(10)^{s-1}1} &= l_{(10)^{s-1}1}, & r'_{(10)^{s-1}1} &= r_{(10)^{s-1}1}, \\
  l'_{(01)^s} &= l_{(01)^s} + x l_{(10)^{s-1}1}, & r'_{(01)^s} &= r_{(01)^s} + x r_{(10)^{s-1}1}, \\
  l'_{(10)^s} &= l_{(10)^s} + x l_{(10)^{s-1}1}, & r'_{(10)^s} &= r_{(10)^s}, \\
  l'_{(01)^s 0} &= l_{(01)^s 0} + x(l_{(01)^s} + l_{(10)^s}) + x^2 l_{(10)^{s-1}1}, & r'_{(01)^s 0} &= r_{(01)^s 0} + x r_{(10)^s}.
  \end{aligned}
\end{equation}
\emph{Which coordinates the formula uses.} The new value at a string of the $1$-branch uses only the $1$-branch, $\eta$ and $*$. The new value at a string of the $0$-branch of length $n$ uses strings of the $0$-branch of length $n - 1$ and strings of the $1$-branch of length $n-1$ and $n - 2$. Hence \eqref{eq:t0} is a well-defined map on $\Gamma(\Omega_{a',b'}, q)$ whenever $a' \le b' + 1$, in particular for $(a',b') = (a,b)$ and for $(a',b') = (b,a)$ (recall $a - b \in \{0,1\}$). It is triangular with identity linear part on each coordinate, so it is a bijection.

\emph{It preserves adjacency.} We check \eqref{eq:inc} string by string; the check at a string uses only the equations at that string and at shorter strings, so it holds on every $\Gamma(\Omega_{a',b'}, q)$ with $a' \le b'+1$. At $\eta$: $l'_\eta + r'_\eta = l_\eta + x l_* + r_\eta = l_*(r_* + x) = l'_* r'_*$. At $0$: $l'_0 + r'_0 = (l_0 + r_0) + x(l_\eta + r_\eta) + x l_\eta + x^2 l_* = r_* l_\eta + x l_* r_* + x l_\eta + x^2 l_* = (r_* + x)(l_\eta + x l_*) = r'_* l'_\eta$. At $1$: $l'_1 + r'_1 = l_1 + r_1 = l_* r_\eta = l'_* r'_\eta$. For $s \ge 1$, assuming the formula at $(10)^{s-1}1$ and $(01)^{s-1}0$:
\begin{itemize}
  \item At $(01)^s$: $l'_{(01)^s} + r'_{(01)^s} = l_* r_{(01)^{s-1}0} + x l_* r_{(10)^{s-1}} = l'_* r'_{(01)^{s-1}0}$ (with $r_{(10)^0} := r_\eta$).
  \item At $(10)^s$: $l'_{(10)^s} + r'_{(10)^s} = r_* l_{(10)^{s-1}1} + x l_{(10)^{s-1}1} = r'_* l'_{(10)^{s-1}1}$.
  \item At $(01)^s 0$: $l'_{(01)^s 0} + r'_{(01)^s 0} = r_* l_{(01)^s} + x r_* l_{(10)^{s-1}1} + x l_{(01)^s} + x^2 l_{(10)^{s-1}1} = r'_* l'_{(01)^s}$.
  \item At $(10)^s 1$: $l'_{(10)^s 1} + r'_{(10)^s 1} = l_* r_{(10)^s} = l'_* r'_{(10)^s}$.
\end{itemize}

\emph{The shift $t_{1,y}$.} Let $\bar\gamma$ denote $\gamma$ with every digit complemented, so $\overline{\Omega_{a,b}} = \Omega_{b,a}$. The map $\Psi$ sending a point $r$ of $\Gamma(\Omega_{b,a}, q)$ to the line $l$ of $\Gamma(\Omega_{a,b}, q)$ with $l_* = r_*$ and $l_{\bar\gamma} = r_\gamma$, and a line $l$ to the point $r$ with $r_* = l_*$ and $r_{\bar\gamma} = l_\gamma$, is an isomorphism $\Gamma(\Omega_{b,a}, q) \to \Gamma(\Omega_{a,b}, q)$ exchanging points and lines: it carries the $\eta$-equation of \eqref{eq:inc} to itself and the equation at $\beta 0$ to the equation at $\bar\beta 1$, and conversely. It maps $[0]$ to $(0)$. We define $t_{1,y} := \Psi \circ t_{0,y} \circ \Psi^{-1}$, where $t_{0,y}$ is \eqref{eq:t0} on $\Gamma(\Omega_{b,a}, q)$, valid by the previous paragraph. So $t_{1,y}$ is an automorphism of $D(k,q)$ preserving points and lines, fixing $(0)$, sending $l_* \mapsto l_* + y$ and fixing $r_*$. Explicitly, $r'_* = r_*$, $l'_* = l_* + y$, $r'_\eta = r_\eta + y r_*$, $l'_\eta = l_\eta$, $r'_1 = r_1 + 2y r_\eta + y^2 r_*$, $l'_1 = l_1 + y l_\eta$, and \eqref{eq:t0} with $r \leftrightarrow l$, $x \to y$ and all digits complemented. When $k$ is odd, $\Psi$ relates two different graphs, so this is not a symmetry of $D(k,q)$ itself; when $k$ is even, $\Omega_{b,a} = \Omega_{a,b}$ and $\Psi$ is the polarity $\phi$ used in Section~\ref{sec:proof}. The Python checker confirms the explicit formulas for both shifts for $3 \le k \le 12$ (Section~\ref{sec:verification}). Statements below about $t_{1,y}$, $Q'$ and points follow from those about $t_{0,x}$, $Q$ and lines on $\Gamma(\Omega_{b,a}, q)$, transported by $\Psi$; the arguments of Appendices~\ref{app:filt}--\ref{app:ab} use only $|a'-b'| \le 1$.

\subsection{The filtration and \texorpdfstring{$[P_2, P_2] = \Frat(P_2) = P_2^{(3)}$}{[P2,P2]=Frat(P2)=P2(3)}}\label{app:filt}

Let $\Omega = \Omega_{a,b}$. Cheng, Tang and Wang \cite[Lemma~2]{CTW17} (restated in \cite[Lemma~2]{ZCTX26}) give, for each $\alpha \in \Omega$ with $S_\Omega(\alpha) \subseteq \Omega$, where $S_\Omega(\alpha) = \{\beta \in \{0,1\}^* : \{\alpha 01 \beta, \alpha 10 \beta\} \cap \Omega \neq \emptyset\}$, and each $c \in \mathbb{F}_q$, an automorphism $\theta_{c,\alpha}$ of $\Gamma(\Omega, q)$. The hypothesis holds for every $\alpha \in \Omega$: if $\alpha 01 \beta$ or $\alpha 10 \beta$ lies in $\Omega$, it is an alternating string of length at most $\max(a,b)$, so its suffix $\beta$ is an alternating string (possibly $\eta$) of length at most $\max(a,b) - 2 \le \min(a,b) - 1$, hence $\beta \in \Omega$ (for $k = 3$, $S_{\Omega_{1,0}}(\alpha) = \emptyset$). The map $\theta_{c,\alpha}$ acts by
\[
  \begin{aligned}
    (\theta_{c,\alpha}(l))_\alpha &= l_\alpha + c, & (\theta_{c,\alpha}(r))_\alpha &= r_\alpha - c, \\
    (\theta_{c,\alpha}(l))_{\alpha 0} &= l_{\alpha 0}, & (\theta_{c,\alpha}(r))_{\alpha 0} &= r_{\alpha 0} + c r_*, \\
    (\theta_{c,\alpha}(l))_{\alpha 1} &= l_{\alpha 1} - c l_*, & (\theta_{c,\alpha}(r))_{\alpha 1} &= r_{\alpha 1}, \\
    (\theta_{c,\alpha}(l))_{\alpha 01\beta} &= l_{\alpha 01\beta} + c l_\beta, & (\theta_{c,\alpha}(r))_{\alpha 01\beta} &= r_{\alpha 01\beta} + c r_\beta, \\
    (\theta_{c,\alpha}(l))_{\alpha 10\beta} &= l_{\alpha 10\beta} - c l_\beta, & (\theta_{c,\alpha}(r))_{\alpha 10\beta} &= r_{\alpha 10\beta} - c r_\beta,
  \end{aligned}
\]
and fixes all other coordinates, including $r_*$ and $l_*$. (In general $\theta_{c,\alpha}^{-1} \neq \theta_{-c,\alpha}$; for instance $\theta_{-c,\eta} \theta_{c,\eta}$ shifts $l_{01}$ by $-c^2$ and $l_{10}$ by $+c^2$.)

Set $G_{\mathrm{full}} := \langle \theta_{c,\alpha} : \alpha \in \Omega, c \in \mathbb{F}_q \rangle$, $G_{\mathrm{full}}^{(d)} := \langle \theta_{c,\alpha} : |\alpha| \ge d, c \in \mathbb{F}_q \rangle$, $H_0 := \{l \in \mathcal{L}_k : l_* = 0\}$, and $H_0^{(d)} := \{l \in H_0 : l_\gamma = 0 \text{ for } |\gamma| < d\}$. By induction on string length, $G_{\mathrm{full}}^{(d)}$ acts transitively on $H_0^{(d)}$. Any $h \in G_{\mathrm{full}}$ with $h([0]) \in C$ stabilizes $C$, and its restriction to $C$ fixes the first coordinate of every vertex. If $g \in P_2$ has $g([0]) = h([0])$ (Lemma~\ref{lem:K}(2)), then $g^{-1} h|_C$ fixes $[0]$ and every first coordinate, so $h|_C = g$ by (R). Thus restriction maps $G_{\mathrm{full}} \cap \Stab(C)$ into $P_2$, and an element of $G_{\mathrm{full}} \cap \Stab(C)$ is determined on $C$ by its value at $[0]$.

On $H_0$, $\theta_{x,\alpha}|_{H_0}(l) = (I + x A_\alpha) l + x e_\alpha$ where $A_\alpha(e_\delta) = e_{\alpha 01 \delta} - e_{\alpha 10 \delta}$ (with $e_w := 0$ for $w \notin \Omega$). Let $\mathcal{U}^{(d)}$ be the group of affine maps $h(l) = (I + N)l + v$ on $H_0$ with $v_\gamma = 0$ for $|\gamma| < d$ and $N$ raising string length by at least $d + 2$; then $G_{\mathrm{full}}^{(d)}|_{H_0} \le \mathcal{U}^{(d)}$. For $g \in P_2^{(d)}$ with grade-$d$ shifts $c_\gamma = g([0])_\gamma$ ($|\gamma| = d$), let $h_0 = \prod_{|\gamma|=d} \theta_{c_\gamma, \gamma} \in G_{\mathrm{full}}^{(d)}$; then $h_0^{-1}(g([0])) \in H_0^{(d+1)}$, so transitivity of $G_{\mathrm{full}}^{(d+1)}$ gives $h' \in G_{\mathrm{full}}^{(d+1)}$ with $h := h_0 h' \in G_{\mathrm{full}}^{(d)}$ and $h([0]) = g([0]) \in C$. Hence $h$ stabilizes $C$ and $h|_C = g$ by the previous paragraph. Because every generator of $G_{\mathrm{full}}^{(d)}$ fixes all coordinates of length $< d$ on all of $D(k,q)$, $P_2^{(d)}$ is the subgroup of all $g \in P_2$ fixing every coordinate of length $< d$ on $C$, and the lift's linear part satisfies $N(e_\delta) \equiv \sum_{|\gamma|=d} c_\gamma A_\gamma(e_\delta)$ modulo lengths $\ge |\delta| + d + 3$.

For $h_i(l) = (I + N_i)l + v_i \in \mathcal{U}^{(d_i)}$ ($i = 1, 2$), writing $u = (h_2 h_1)^{-1}(l)$ gives
\[
  [h_1, h_2](l) = l + (N_1 N_2 - N_2 N_1) u + (N_1 v_2 - N_2 v_1),
\]
so $[\mathcal{U}^{(d_1)}, \mathcal{U}^{(d_2)}] \le \mathcal{U}^{(d_1 + d_2 + 2)}$. Lifting $g_i \in P_2^{(d_i)}$ to $h_i$ as above and evaluating $[g_1, g_2] = [h_1, h_2]|_C$ at $[0]$ gives $[P_2^{(d_1)}, P_2^{(d_2)}] \le P_2^{(d_1 + d_2 + 2)}$ and
\[
  [g_1, g_2]([0]) \equiv N_1 v_2 - N_2 v_1 \pmod{\text{lengths } \ge d_1 + d_2 + 3}.
\]
In particular, if $g_1 \in P_2^{(|\alpha|)}$ has unique grade-$|\alpha|$ shift $x e_\alpha$ and $g_2 \in P_2^{(|\beta|)}$ has unique grade-$|\beta|$ shift $y e_\beta$, then
\[
  [g_1, g_2]([0]) \equiv xy(e_{\alpha 01 \beta} - e_{\alpha 10 \beta} - e_{\beta 01 \alpha} + e_{\beta 10 \alpha}) \pmod{\text{lengths } \ge |\alpha| + |\beta| + 3}.
\]

For each $d \ge 0$, $(g([0])_\gamma)_{|\gamma|=d}$ embeds $P_2^{(d)}/P_2^{(d+1)}$ into $W_d$, where $W_d = \bigoplus_{|\gamma|=d} \mathbb{F}_q$ except when $d = 2s \ge 2$ and $4s + 2 \le k$, where $a_{s+1}(g([0])) = 0$ forces $g([0])_{(01)^s} = g([0])_{(10)^s}$ and $W_{2s} = \{(c,c) : c \in \mathbb{F}_q\}$. Since $\prod_d |W_d| = q^{|\Omega| - \lfloor (k-2)/4 \rfloor} = q^{m-1} = |P_2|$, $P_2^{(d)}/P_2^{(d+1)} \cong W_d$ for all $d$.

By the filtration, $[P_2, P_2] \le P_2^{(2)}$, and at grade $2$ the only pair is $\alpha = \beta = \eta$, giving $0$; hence $[P_2, P_2] \le P_2^{(3)}$. Downward induction on $d \ge 3$ gives equality: for odd $d = 2s + 1$, pairing $\eta$ with $(01)^{s-1}0$ (respectively $(10)^{s-1}1$) yields $+2xy e_{(01)^s 0}$ (respectively $-2xy e_{(10)^s 1}$), nonzero since $p$ is odd; for even $d = 2s \ge 4$, pairing $0$ with $(10)^{s-2}1$ yields $-xy(e_{(01)^s} + e_{(10)^s})$, spanning $W_{2s}$ (including $k = 4s + 1$). Finally, for $g \in P_2$ with lift $h(l) = (I+N)l + v \in \mathcal{U}^{(0)}$, $g^p([0]) = \sum_{j=1}^p \binom{p}{j} N^{j-1} v$ vanishes on lengths $\le 2$ (as $p \mid \binom{p}{1}, \binom{p}{2}$ and $N^{j-1} v$ has length $\ge 4$ for $j \ge 3$). Hence $\Frat(P_2) = [P_2, P_2] = P_2^{(3)}$, and $|P_2/P_2^{(3)}| = |W_0||W_1||W_2| = q^2, q^3, q^4$ for $k = 3, 4, \ge 5$.

\subsection{The abelianization \texorpdfstring{$\varphi$}{phi}, leading terms, and the quotients by \texorpdfstring{$[Q,Q]$}{[Q,Q]} and \texorpdfstring{$[Q',Q']$}{[Q',Q']}}\label{app:ab}

For $g_1, g_2 \in P_2$ with lifts $h_i(l) = (I+N_i)l + v_i \in \mathcal{U}^{(0)}$, $(g_1 g_2)([0]) = v_1 + v_2 + N_1 v_2$. Since $N_1(e_\eta) \equiv (v_1)_\eta(e_{01} - e_{10})$ modulo length $\ge 3$, coordinates $\eta, 0, 1$ add directly, while $(g_1 g_2)([0])_{01} = (v_1)_{01} + (v_2)_{01} + (v_1)_\eta (v_2)_\eta$ ($k \ge 5$) and $(g_1 g_2)([0])_{10} = (v_1)_{10} + (v_2)_{10} - (v_1)_\eta (v_2)_\eta$ ($k \ge 6$). Define $\varphi : P_2 \to \mathbb{F}_q^d$ ($d = 2, 3, 4$ for $k = 3, 4, \ge 5$) by
\begin{gather*}
  \varphi(g) := (g([0])_\eta, g([0])_0) \quad (k = 3), \qquad \varphi(g) := (g([0])_\eta, g([0])_0, g([0])_1) \quad (k = 4), \\
  \varphi(g) := (g([0])_\eta, g([0])_0, g([0])_1, g([0])_{01} - \tfrac{1}{2} g([0])_\eta^2) \quad (k = 5), \\
  \varphi(g) := (g([0])_\eta, g([0])_0, g([0])_1, \tfrac{1}{2}(g([0])_{01} + g([0])_{10})) \quad (k \ge 6).
\end{gather*}
By the two displayed sums, $g([0])_{01} - \frac{1}{2} g([0])_\eta^2$ (for $k = 5$) and $\frac{1}{2}(g([0])_{01} + g([0])_{10})$ (for $k \ge 6$) are additive, so $\varphi$ is a homomorphism. Its kernel is $P_2^{(3)}$ (using $a_2(g([0])) = 0$ for $k \ge 6$, which makes $g([0])_{01} = g([0])_{10}$ there), and $|P_2/P_2^{(3)}| = q^d$ by Appendix~\ref{app:filt}, so $\varphi$ induces an isomorphism $P_2/P_2^{(3)} \to \mathbb{F}_q^d$. Applying $t_{1,-y}$, $t_{0,x}$, $t_{1,y}$, $t_{0,-x}$ in turn to $[0]$ gives $\tau(x,y)([0])$ at grades $\le 2$: $(l_\eta, l_0, l_1, l_{01}, l_{10}) = (-xy, x^2 y, -xy^2, x^2 y^2, 0)$, whence $\varphi(\tau(x,y)) = (-xy, x^2 y, -xy^2, \frac{1}{2} x^2 y^2)$.

On $H_0$, $t_{0,x}|_{H_0} = I + T_{0,x}$ is linear; reading off \eqref{eq:t0} with $l_* = 0$, $T_{0,x}(e_\eta) = 2x e_0$, $T_{0,x}(e_{(10)^{s-1}1}) = x(e_{(01)^s} + e_{(10)^s}) + x^2 e_{(01)^s 0}$, $T_{0,x}(e_{(01)^s}) = T_{0,x}(e_{(10)^s}) = x e_{(01)^s 0}$ and $T_{0,x}(e_{(01)^s 0}) = 0$ ($s \ge 1$; terms whose string is not in $\Omega_{a,b}$ are omitted). For $g \in P_2^{(d)}$ with lift $h(l) = (I+N)l + v \in \mathcal{U}^{(d)}$, expanding $[t_{0,x}, h]([0]) = (I + T_{0,x}) h (I + T_{0,x})^{-1} h^{-1}([0])$ using $h^{-1}([0]) \equiv -v$ modulo length $\ge 2d+2$ gives $[t_{0,x}, g]([0]) \equiv T_{0,x}(v_g)$ modulo length $\ge d+2$; the statement for $T_{1,y}$ on $\{r_* = 0\}$ follows by transport with $\Psi$.

Thus $[Q, Q]$ contains $P_2^{(3)}$, the $e_0$ direction ($T_{0,x}(e_\eta) = 2x e_0$), and for $k \ge 5$ the grade-$2$ part $W_2$ ($T_{0,x}(e_1) \equiv x(e_{01}+e_{10})$). Conversely, on the projection $\pi_Q : CD(k,q) \to \Gamma(\{\eta, 1\}, q)$ ($k \ge 4$) retaining $(*, \eta, 1)$, $Q$ acts on points $(r_*, r_\eta, r_1)$ by translations $(r_* + x, r_\eta - c_\eta, r_1 - c_1)$, an abelian group of order $q^3$. Hence $[Q,Q] = \ker(Q \text{ on } \Gamma(\{\eta, 1\}, q))$ and $|Q/[Q,Q]| = q^3$ ($q^2$ for $k = 3$).

It remains to identify the quotient graph, on lines as well as on points. The projection $\pi_Q$ maps edges to edges, because the equations \eqref{eq:inc} at $\eta$ and at $1$ involve only the coordinates $*, \eta, 1$. It preserves first coordinates, and in both graphs the neighbors of a vertex are parametrized by their first coordinates, so $\pi_Q$ maps the neighborhood of each vertex of $C$ bijectively onto the neighborhood of its image. The target $\Gamma(\{\eta, 1\}, q) \cong D(3,q)$ is connected, so $\pi_Q$ is onto, and for adjacent vertices of the target the edges between their fibers form a perfect matching; hence every fiber, of a point or of a line, has $q^m / q^3 = q^{m-3}$ elements. The group $[Q,Q] \le P_2$ acts freely on points and on lines by (R), with orbits of size $|[Q,Q]| = q^{m-3}$. It acts trivially on projected points, and hence also on projected lines, because distinct lines of $\Gamma(\{\eta,1\},q)$ have distinct neighborhoods (there is no $4$-cycle). So each $[Q,Q]$-orbit lies in a fiber of the same size and equals it. Thus $\pi_Q$ induces a bijection from the vertices of $CD(k,q)/[Q,Q]$ onto those of $\Gamma(\{\eta,1\},q)$, mapping edges onto edges, and $CD(k,q)/[Q,Q] \cong \Gamma(\{\eta, 1\}, q)$, which is $D(3,q)$ with points and lines exchanged by the stated relabeling. Transporting by $\Psi$, $CD(k,q)/[Q',Q'] \cong \Gamma(\{\eta, 0\}, q) = D(3,q) \cong W_2(q)$ and $|Q'/[Q',Q']| = q^3$ for all $k \ge 3$ (for $k = 3$ the $1$-branch of $\Omega_{0,1}$ has length $1$).

\section{Remaining proofs, case checks and small fields}\label{app:cases}

The items follow the order of the main text.

\subsection{No \texorpdfstring{$4$}{4}-cycles in \texorpdfstring{$D(k,q)$}{D(k,q)}}\label{cp:c4}
If distinct points $r \ne r'$ of $D(k,q)$ were both adjacent to distinct lines $l \ne l'$, subtracting the $\eta$-equations of \eqref{eq:inc} for the four edges would give $(r_* - r'_*)(l_* - l'_*) = 0$; but $r_* \ne r'_*$ because $r, r'$ are distinct neighbors of $l$, and likewise $l_* \ne l'_*$.

\subsection{Proof of Lemma~\ref{lem:blocks}}\label{cp:blocks}
\begin{proof}
A proper block $B \ni (0)$ corresponds to $M$ with $K_{(0)} \le M < K$. Since $T \rtimes \Phi \le K_{(0)} \le M$, Dedekind's modular law gives $M = U \rtimes (T \rtimes \Phi)$ where $U = M \cap P$ satisfies $P_{(0)} \le U < P$ and is $T$-invariant. In $P/[P,P] = P/P_2 \cong \mathbb{F}_q^{(1,0)} \oplus \mathbb{F}_q^{(0,1)}$, $m_{a,b}$ acts as $(x,y) \mapsto (ax, by)$. Since $q > 2$, the only $T$-invariant additive subgroups are $\{0\}$, $\mathbb{F}_q^{(1,0)}$, $\mathbb{F}_q^{(0,1)}$, and the whole space. Because $P_{(0)}$ maps onto $\mathbb{F}_q^{(0,1)}$, either $U[P,P] = P$ (impossible, as $[P,P] \le \Frat(P)$ would force $U = P$) or $U \le P_{(0)} P_2 = Q'$, whence $B = U \cdot (0) \subseteq \{r_* = 0\}$. The line side is the same.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:free}}\label{cp:freeproof}
\begin{proof}
(1) By Lemma~\ref{lem:blocks}, $B \subseteq \{r_* = 0\}$; equality is excluded since $G^+$ does not preserve the first-coordinate classes. Since $\mathcal{B}$ is coarsest, $\mathcal{G}$ acts primitively on $\mathcal{B}$.

(2) The $q$ neighbors of any line $l$ have distinct first coordinates, hence lie in $q$ distinct blocks of $\mathcal{B}$ (each block lies in one class by Lemma~\ref{lem:blocks}), so $N_l$ fixes $\Nb(l)$ pointwise. As $N_{(0)} \trianglelefteq G^+_{(0)}$ and $G^+_{(0)}$ is $2$-transitive on $\Nb((0))$ (Lemma~\ref{lem:K}(4)), $N_{(0)}$ acts on $\Nb((0))$ trivially or transitively.

\emph{Locally trivial case.} Suppose $N_{(0)}$ fixes $\Nb((0))$ pointwise. As $G^+$ is transitive on points and $N \trianglelefteq G^+$, every $N_r$ fixes $\Nb(r)$ pointwise, as every $N_l$ fixes $\Nb(l)$. For an edge $r \sim l$ this gives $N_r \le N_l$ and $N_l \le N_r$, so $N_r = N_l$. By connectivity all vertex stabilizers in $N$ are equal; this common subgroup fixes every vertex, so it is trivial. Thus $N$ acts freely.

\emph{Locally transitive case.} If $N_{(0)}$ is transitive on $\Nb((0))$, following the images of the points $(x,0,\dots,0)$ shows $\tau(x,y) \in \Stab_P(B)$ for all $x, y$, so $P_2 \le \Stab_P(B)$ by Lemma~\ref{lem:comm}(3), contradicting $|B| < q^{m-1}$ (Appendix~\ref{cp:loctrans}).

So $N$ acts freely on $\mathcal{P}$ and $\mathcal{L}$, and every line of $\Gamma'$ has degree $q$. For a point $r$, if $l$ and $l' = n(l)$ ($n \in N$) are both neighbors of $r$, then $r$ and $n(r)$ are neighbors of $l'$ in the same block of $\mathcal{B}$, forcing $n(r) = r$, hence $n = 1$ and $l' = l$. So $\Gamma'$ is $q$-regular at points as well and $C \to \Gamma'$ is a covering. Since the $N$-orbits on $\mathcal{P}$ lie inside blocks of $\mathcal{B}$ and $\mathcal{G}$ is faithful on $\mathcal{B}$, $\mathcal{G}$ is faithful on $\mathcal{P}'$.

(3) A $4$-cycle in $\Gamma'$ would lift to a path of length four in $C$ from $(0)$ to another point of $B$; the same computation with $\tau$ and the scalings then forces $P_2 \le \Stab_P(B)$, a contradiction (Appendix~\ref{cp:free3}).
\end{proof}

\subsection{Lemma~\ref{lem:free}(2), locally transitive case}\label{cp:loctrans}
In this case of the proof of Lemma~\ref{lem:free}(2) we derive a contradiction from the transitive action. Suppose $N_{(0)}$ is transitive on $\Nb((0))$. For $x, y \in \mathbb{F}_q^*$, take $g \in N_{(0)}$ mapping $[0]$ to $l_y = t_{1,y}([0])$. For $r^{(x)} = (x,0,\dots,0) \in \Nb([0])$, $g(r^{(x)}) \in \Nb(l_y)$ lies in the same block as $r^{(x)}$, so has first coordinate $x$, forcing $g(r^{(x)}) = t_{1,y} t_{0,x}((0))$. Applying $t_{0,-x}$ gives $\tau(x,y)((0)) \in B$. Writing $B = U_2 \cdot (0)$ with $U_2 = P_2 \cap \Stab_P(B)$ (Lemma~\ref{lem:K}(2)), we get $\tau(x,y) \in U_2$ for all $x, y$, so $P_2 = \langle \tau(x,y) \rangle \le U_2$ by Lemma~\ref{lem:comm}(3), contradicting $|B| < q^{m-1}$.

\subsection{Lemma~\ref{lem:free}(3)}\label{cp:free3}
In this step we show that the quotient graph has no cycle of length four. Let $U_2 = P_2 \cap \Stab_P(B)$ as above. By edge-transitivity of $K$, a $4$-cycle in $\Gamma'$ through $0_P \sim 0_L$ lifts to a non-backtracking path $(0) \sim [0] \sim r^{(1)} \sim l^{(2)} \sim w$ in $C$ with $w \in N \cdot (0) \subseteq B \subseteq \{r_* = 0\}$, $r^{(1)} = t_{0,x}((0))$ and $l^{(2)}_* = y$ ($x, y \in \mathbb{F}_q^*$). Then $l^{(2)} = t_{0,x} t_{1,y}([0])$, and applying $t_{1,-y} t_{0,-x}$ sends $l^{(2)} \mapsto [0]$ and $w \mapsto t_{0,-x}((0))$, so $w = t_{0,x} t_{1,y} t_{0,-x}((0)) = \tau(-x, y)((0)) \in B$. Thus $\tau(-x,y) \in U_2$. Since $T \le K_{(0)}$ normalizes $U_2$, conjugating by $m_{a,b}$ gives $\tau(-ax, by) \in U_2$ for all $a, b \in \mathbb{F}_q^*$, forcing $P_2 \le U_2$, a contradiction.

\subsection{Proof of Lemma~\ref{lem:burnside}}\label{cp:burnside}
\begin{proof}
Because $\mu_a \sigma(x) \mu_a^{-1} = \sigma(ax)$, $\ker(\sigma)$ is an $\mathbb{F}_q$-subspace of $\mathbb{F}_q$, so $|\Sigma| \in \{1, q\}$ where $\Sigma = \sigma(\mathbb{F}_q)$. If $|\Sigma| = q$, all $q - 1$ non-identity elements $\sigma(x) = \mu_x \sigma(1) \mu_x^{-1}$ are conjugate in $\Sym(X)$ and have a common number $f \in \{0, \dots, q-1\}$ of fixed points. By Burnside's orbit-counting lemma, $(q-1)(f+1)/q \in \mathbb{Z}$. Since $\gcd(q, q-1) = 1$ and $1 \le f + 1 \le q$, this forces $f = q - 1$, contradicting $|\Sigma| = q > 1$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:ha}}\label{cp:haproof}
\begin{proof}
Suppose $\mathcal{G} = V \rtimes \mathcal{G}_B$ with $V = \soc(\mathcal{G}) \cong \mathbb{F}_p^M$ regular on $\mathcal{B}$ and $\mathcal{G}_B \le \GL(M, p)$ irreducible on $V$. Let $\widetilde{V} \trianglelefteq G^+$ be the preimage of $V$. The $G^+$-block $\widetilde{V} \cdot (0)$ meets every first-coordinate class, so Lemma~\ref{lem:blocks} forces $\widetilde{V}$ to be transitive on $\mathcal{P}$. Since $\widetilde{V} \cdot (0) \cap B = N \cdot (0)$, we get $|B| = |N|$ and $\mathcal{P}' = \mathcal{B}$, identified with $V$, with $V_{0_P} = 1$.

Because $V_{0_L} \trianglelefteq \mathcal{G}_{0_L}$ and $\mathcal{G}_{0_L}$ is $2$-transitive on $\Nb_{\Gamma'}(0_L)$, $V_{0_L}$ is either trivial or transitive on $\Nb_{\Gamma'}(0_L)$.
\begin{itemize}
  \item \emph{Case A1 ($V_{0_L} = 1$)} is impossible (Appendix~\ref{cp:A1}).
  \item \emph{Case A2 ($V_{0_L}$ transitive on $\Nb_{\Gamma'}(0_L)$):} Here $|V_{0_L}| = q$. For each $l_y = \overline{t_{1,y}}(0_L) \in \Nb_{\Gamma'}(0_P)$, $V_y := V_{l_y}$ has order $q$ and acts regularly on $\Nb_{\Gamma'}(l_y)$, and Lemma~\ref{lem:free}(3) gives $V_y \cap V_{y'} = \{0\}$ for $y \neq y'$. The $q$ orbits of $V$ on $\mathcal{L}'$ pull back to a $G^+$-invariant partition of $\mathcal{L}$ into $q$ blocks of size $q^{m-1}$, which by Lemma~\ref{lem:blocks} are the first-coordinate classes of lines. Hence every element of $\overline{Q}$ normalizes each $V_y$. Lemma~\ref{lem:burnside}, applied to the action of $\overline{t_{0,x}}$ and $\overline{m_{a,1}}$ on each $V_y \setminus \{0\}$, shows $\overline{t_{0,x}} \in V$, and then $\overline{Q} = V$ and $|V| \le |Q/[Q,Q]| \le q^3$ ($q^2$ if $k = 3$) (Appendix~\ref{cp:A2V}).

  An argument with the minimal polynomial of a generator of $\mathbb{F}_q^*$ shows $|V| = q^d$ with $d \in \{2, 3\}$, and $d = 2$ is impossible (Appendix~\ref{cp:A2d}). If $d = 3$ (so $k \ge 4$), $|N| = |[Q,Q]|$ forces $N = [Q,Q]$ and $\Gamma' \cong \Gamma(\{\eta, 1\}, q)$ by Lemma~\ref{lem:comm}(4), with base point $0_P$ the zero point of $\Gamma(\{\eta, 1\}, q)$ (a line of $W_2(q)$). Identifying $V = \mathbb{F}_q^3$ via $(r_*, r_\eta, r_1)$, the lines are the cosets of the subspaces $V_y = \mathbb{F}_q(1, y, y^2)$, so a point $u = (a, b, c) \neq 0$ is at distance at most $4$ from $0_P$ in $\Gamma'$ if and only if $u \in V_{y_1} + V_{y_2}$ for some $y_1 \neq y_2$, that is, $a y_1 y_2 + c = b(y_1 + y_2)$. For odd $q \ge 5$ this equation has a solution exactly when $(a,b) \neq (0,0)$ (Appendix~\ref{cp:A2eq}).
  Hence the set of points at distance at least $6$ from $0_P$ is $\mathbb{F}_q^*(0, 0, 1)$. (They are at distance exactly $6$, since any three of the vectors $(1, y, y^2)$ span $\mathbb{F}_q^3$, but only the lower bound is needed.) This set is invariant under $\mathcal{G}_{0_P}$, so $V_\infty = \mathbb{F}_q(0, 0, 1)$ is a proper nonzero $\mathcal{G}_{0_P}$-invariant subspace, contradicting irreducibility. \qedhere
\end{itemize}
\end{proof}

\subsection{Lemma~\ref{lem:ha}, case A1}\label{cp:A1}
In this case the socle acts regularly on points and on lines of the quotient graph. Suppose $V_{0_L} = 1$. Then $V$ is regular on both $\mathcal{P}'$ and $\mathcal{L}'$. Let $S = \{v \in V : v \cdot 0_L \in \Nb_{\Gamma'}(0_P)\}$; by connectivity of $\Gamma'$, $S$ generates $V$. For $a \in \mathbb{F}_q^* \setminus \{1\}$, $m_{a,1}$ commutes with every $t_{1,y}$ and fixes $(0)$, so $\overline{m_{a,1}}$ fixes $\Nb_{\Gamma'}(0_P)$ pointwise. Regularity of $V$ on $\mathcal{L}'$ forces $\overline{m_{a,1}}$ to centralize $S$, hence $V$, so $\overline{m_{a,1}} = 1$ on $\mathcal{P}'$, contradicting that $m_{a,1}$ moves the first-coordinate classes.

\subsection{Lemma~\ref{lem:ha}, case A2: the image of \texorpdfstring{$Q$}{Q}}\label{cp:A2V}
In this step of case A2 we show that the image of the group $Q$ is the socle $V$. Writing $\overline{t_{0,x}} = (w(x), h_x) \in V \rtimes \mathcal{G}_{0_P}$, $x \mapsto h_x$ is a homomorphism with $\overline{m_{a,1}} h_x \overline{m_{a,1}}^{-1} = h_{ax}$ (Lemma~\ref{lem:K}(3)), and both $h_x$ and $\overline{m_{a,1}}$ act on $V_y \setminus \{0\}$, of size $q - 1$. Lemma~\ref{lem:burnside} gives $h_x|_{V_y} = \mathrm{id}$ for all $y$; since $\bigcup_y V_y$ generates $V$, $h_x = 1$, so $\overline{t_{0,x}} \in V$. By Lemma~\ref{lem:K}(6), $\overline{Q} = \langle \overline{t_{1,y}}\, \overline{t_{0,x}}\, \overline{t_{1,y}}^{-1} \rangle \le V$ is abelian, and it is transitive on $\mathcal{P}'$; hence $\overline{Q} = V$ and $|V| \le |Q/[Q,Q]| \le q^3$ ($q^2$ if $k = 3$) by Lemma~\ref{lem:comm}(4).

\subsection{Lemma~\ref{lem:ha}, case A2: the order of \texorpdfstring{$V$}{V}}\label{cp:A2d}
In this step of case A2 we show that the socle $V$ has order $q^3$ and not $q^2$. The element $\overline{m_{a,1}}$ acts on $V_0 = \{\overline{t_{0,x}}\}$ as multiplication by $a \in \mathbb{F}_q^*$ and commutes with $\overline{t_{1,y}}$, so the minimal polynomial of a generator $a$ of $\mathbb{F}_q^*$ over $\mathbb{F}_p$ annihilates $\overline{m_{a,1}}$ on every $V_y$ and hence on $V$. Thus $|V| = q^d$ with $d \in \{2, 3\}$. If $d = 2$, the remaining line $V_\infty = (V \setminus \bigcup_y V_y) \cup \{0\}$ of the $q+1$ lines of $\mathbb{F}_q^2$ is $\mathcal{G}_{0_P}$-invariant, contradicting irreducibility.

\subsection{Lemma~\ref{lem:ha}, case A2: the equation}\label{cp:A2eq}

We show that $a y_1 y_2 + c = b(y_1 + y_2)$ has a solution with $y_1 \ne y_2$ exactly when $(a,b) \ne (0,0)$, for $(a,b,c) \ne 0$ and odd $q \ge 5$:
  \begin{enumerate}
    \item $a = b = 0, c \neq 0$: no solution;
    \item $a = 0, b \neq 0$: pick $y_1 \neq c/(2b)$ and $y_2 = c/b - y_1 \neq y_1$;
    \item $a \neq 0, b^2 = ac$: take $y_1 = b/a$ and any $y_2 \neq y_1$;
    \item $a \neq 0, D := b^2 - ac \neq 0$: since $|\mathbb{F}_q^*| = q - 1 \ge 4 > 2$, pick $u_0 \in \mathbb{F}_q^*$ with $u_0^2 \neq D$, set $v_0 = D/u_0 \neq u_0$, $y_1 = (u_0 + b)/a$, $y_2 = (v_0 + b)/a$.
  \end{enumerate}

By Guralnick's classification \cite[Theorem~1]{Gur83}, a subgroup of index $p^a > 1$ in a nonabelian simple group $S$ gives, up to an automorphism of $S$, one of the following triples $(S, S_\delta, p^a)$: (a) $(A_{p^a}, A_{p^a-1}, p^a)$ ($p^a \ge 5$); (b) $(\PSL(d, r_0), P_1, (r_0^d-1)/(r_0-1))$ with $d$ prime, where $P_1$ is the stabilizer of a $1$-space (the stabilizer of a hyperplane is its image under the inverse-transpose automorphism, so the same check applies); (c) $(\PSL(2,11), A_5, 11)$; (d) $(M_{11}, M_{10}, 11)$ or $(M_{23}, M_{22}, 23)$; (e) $(\PSU(4,2), 2^4 : A_5, 27)$. In each case $S_\delta$ is maximal in $S$.

\begin{proposition}\label{clm:guralnick}
For every odd prime $p$ and every triple $(S, S_\delta, p^a)$ in (a)--(e), $S_\delta$ has no proper subgroup of $p$-power index; consequently, $(S_\delta)^r$ has no proper subgroup of $p$-power index for any $r \ge 1$.
\end{proposition}

\begin{proof}
We check cases (a)--(e):
\begin{itemize}
  \item \emph{(a) $S_\delta = A_{p^a - 1}$ ($p^a \ge 5$ odd):} for $p^a = 5, 7$, $|A_4| = 12$ and $|A_6| = 360$ are coprime to $p$. Let $p^a \ge 9$ and $n = p^a - 1$. If $H < A_n$ is intransitive with an orbit of size $j$ ($1 \le j \le n - 1$), then $\binom{n}{j}$ divides $[A_n : H]$, and by Lucas's theorem ($n$ has all base-$p$ digits equal to $p - 1$) $p \nmid \binom{n}{j}$. If $H$ is transitive and has $p$-power index, a maximal subgroup $M \ge H$ also has $p$-power index; by Guralnick's theorem applied to the simple group $A_n$ ($n \ge 8$), $[A_n : M] = n$, which is even and so not a power of the odd prime $p$.
  \item \emph{(b) $S = \PSL(d, r_0)$, $p^a = (r_0^d - 1)/(r_0 - 1)$, $d$ prime, $S_\delta$ the stabilizer of a $1$-space or of a hyperplane:} these two subgroups are isomorphic, and $|S_\delta|$ divides $r_0^{\binom{d}{2}}(r_0-1)\prod_{i=1}^{d-1}(r_0^i - 1)$. Clearly $p \nmid r_0$. If $p \mid (r_0^i - 1)$ for some $1 \le i < d$, then $\ord_p(r_0) \mid \gcd(i, d) = 1$, so $p \mid (r_0 - 1)$ and $p \mid \sum_{j=0}^{d-1} r_0^j \equiv d \pmod p$, forcing $d = p$. By the lifting-the-exponent lemma ($p$ odd, $p \mid (r_0 - 1)$), $v_p((r_0^p - 1)/(r_0 - 1)) = 1$, forcing $p^a = p$, impossible since $(r_0^p - 1)/(r_0 - 1) > p$ for $r_0 \ge 2$ and $p \ge 3$. Thus $p \nmid |S_\delta|$.
  \item \emph{(c)--(d):} $|A_5| = 60$ and $|M_{10}| = 720$ are coprime to $11$, and $|M_{22}| = 443{,}520$ is coprime to $23$.
  \item \emph{(e) $S_\delta = 2^4 : A_5$, $p = 3$:} let $O_2 \cong 2^4$ be its normal elementary abelian subgroup of order $16$, and let $H \le S_\delta$ have $3$-power index. Then $[O_2 : O_2 \cap H] = [O_2 H : H]$ is a power of $2$ dividing $[S_\delta : H]$, a power of $3$, so $O_2 \le H$. Then $H/O_2 \le A_5$ has $3$-power index, which is $1$ or $3$ since $9 \nmid 60$; index $3$ is impossible because $A_5$ is simple of order $60 > 6$ and so has no subgroup of index $3$. Hence $H = S_\delta$.
\end{itemize}
For $M^r = M^{r-1} \times M$ ($M = S_\delta$, $r \ge 2$), if $H \le M^r$ has $p$-power index, the projection $\pi_2(H) \le M$ has $p$-power index, so $\pi_2(H) = M$; then $H \cap M^{r-1}$ has index $[M^r : H]$ in $M^{r-1}$, a power of $p$, so $M^{r-1} \le H$ by induction, giving $H = M^r$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:aspa}}\label{cp:aspaproof}
\begin{proof}
Suppose $W = \soc(\mathcal{G}) = S_1 \times \dots \times S_r \cong S^r$ ($r \ge 1$, $S$ nonabelian simple) acts in product action on $\mathcal{B} = \Delta^r$, with $|\Delta| = [S : S_\delta] = p^a$. Then $S_\delta$ is a subgroup of $p$-power index in the simple group $S$, so Guralnick's classification \cite[Theorem~1]{Gur83} applies. Its consequence for us is that $S_\delta$ is maximal in $S$ and $(S_\delta)^r$ has no proper subgroup of $p$-power index (Proposition~\ref{clm:guralnick} in Appendix~\ref{app:cases}, which lists the cases of \cite[Theorem~1]{Gur83} and checks each).

As in Lemma~\ref{lem:ha}, $W$ is transitive on $\mathcal{P}'$, so $[W_B : W_{0_P}] = |B|/|N|$ is a power of $p$; thus $W_{0_P} = W_B = (S_\delta)^r$, $|B| = |N|$, and $\mathcal{P}' = \Delta^r$. Since $W_{0_P} \trianglelefteq \mathcal{G}_{0_P}$ has no subgroup of index $q = p^e$, $W_{0_P}$ fixes $\Nb_{\Gamma'}(0_P)$ pointwise. If $W_{0_L}$ also fixed $\Nb_{\Gamma'}(0_L)$ pointwise, connectivity would force $W_{0_P} = 1$, contradicting faithfulness ($|S_\delta| \ge 12$). Hence $W_{0_L}$ is transitive on $\Nb_{\Gamma'}(0_L)$, $[W_{0_L} : W_{0_P} \cap W_{0_L}] = q$, and the $q$ orbits of $W$ on $\mathcal{L}'$ pull back to the first-coordinate classes of lines by Lemma~\ref{lem:blocks}.

Every subgroup $H \le W$ containing $W_{0_P} = \prod_i (S_\delta)_i$ has the form $\prod_{i \in I} S_i \times \prod_{i \notin I} (S_\delta)_i$ (Appendix~\ref{cp:overgroups}). Applying this to each $W_{l_y}$ ($l_y \in \Nb_{\Gamma'}(0_P)$) yields subsets $I_y \subseteq \{1, \dots, r\}$ with $p^{a|I_y|} = q$ (so $|I_y| = s$ is constant), and $\Nb_{\Gamma'}(l_y) = W_{l_y} \cdot 0_P$ is the set of points differing from $0_P$ only in the coordinates in $I_y$. By Lemma~\ref{lem:free}(3), $|\Nb_{\Gamma'}(l_y) \cap \Nb_{\Gamma'}(l_{y'})| = |\Delta|^{|I_y \cap I_{y'}|} = 1$, so the $I_y$ are pairwise disjoint, and connectivity forces $\bigcup_y I_y = \{1, \dots, r\}$. Grouping coordinates by the $I_y$ identifies $\mathcal{P}'$ with $\widetilde{\Delta}^{\mathbb{F}_q}$, where $|\widetilde{\Delta}| = p^{as} = q$: a point is a word with one letter for each $y \in \mathbb{F}_q$. The lines are the sets of $q$ words that agree except in one position $y$, and $y$ labels the parallel class of the line. So $\Gamma'$ is the Hamming incidence graph on $\widetilde{\Delta}^{\mathbb{F}_q}$; its parallel class $y$ is the $W$-orbit of $l_y$, which is the image of the first-coordinate class $\{l_* = y\}$.

The elements of $\overline{Q}$ and $\overline{m_{a,1}}$ fix each parallel class, so they act coordinatewise, as elements of $\Sym(\widetilde{\Delta})^{\mathbb{F}_q}$; Lemma~\ref{lem:burnside} then shows that $\overline{t_{0,x}}$ changes only position $0$, so $\overline{Q}$ is abelian and transitive on $\mathcal{P}'$ (Appendix~\ref{cp:coordwise}). Hence $q^q = |\mathcal{P}'| \le |\overline{Q}| \le |Q/[Q,Q]| \le q^3$, impossible for $q > 3$.
\end{proof}

\subsection{Lemma~\ref{lem:aspa}: overgroups of the point stabilizer}\label{cp:overgroups}
In this step of the proof of Lemma~\ref{lem:aspa} we describe the subgroups of the socle that contain the point stabilizer. For any subgroup $H \le W$ containing $W_{0_P} = \prod_i (S_\delta)_i$, let $I = \{i : \pi_i(H) \neq (S_\delta)_i\}$. Maximality of $(S_\delta)_i$ in $S_i$ gives $\pi_i(H) = S_i$ for $i \in I$; since $Z(S_i) = 1$ and $(S_\delta)_i \neq 1$, $[H, (S_\delta)_i]$ gives a nontrivial normal subgroup of $S_i$ inside $H \cap S_i$, forcing $S_i \le H$. Thus $H = \prod_{i \in I} S_i \times \prod_{i \notin I} (S_\delta)_i$.

\subsection{Lemma~\ref{lem:aspa}: the coordinatewise action}\label{cp:coordwise}
In this step of the proof of Lemma~\ref{lem:aspa} we show that the image of the group $Q$ is abelian and transitive. The elements of $\overline{Q}$ and of $\{\overline{m_{a,1}}\}$ fix every first-coordinate class of lines ($Q$ and $m_{a,1}$ fix $l_*$), so they fix each parallel class. Such an element $g$ preserves, for each $y$, the relation ``agree except in position $y$''; hence for each $z$ it preserves the relation ``same letter in position $z$'', which is the equivalence relation generated by the relations for $y \ne z$. So $g$ acts as a tuple $(g_y)_y \in \Sym(\widetilde{\Delta})^{\mathbb{F}_q}$, with $g(w)_y = g_y(w_y)$. Write $\overline{t_{0,x}} = (\sigma_y(x))_y$ and $\overline{m_{a,1}} = (\mu_y(a))_y$. For $y \neq 0$, both $\overline{t_{0,x}}$ (which moves $0_P$ along $l_0$, changing only position $0$) and $\overline{m_{a,1}}$ (which fixes $0_P$) fix the letter $\delta_y$ of $0_P$ in position $y$, and $\mu_y(a) \sigma_y(x) \mu_y(a)^{-1} = \sigma_y(ax)$ on $\widetilde{\Delta} \setminus \{\delta_y\}$, of size $q - 1$. Lemma~\ref{lem:burnside} gives $\sigma_y(x) = 1$ for all $y \neq 0$, so $\overline{t_{0,x}}$ changes only position $0$. The element $\overline{t_{1,y}}$ maps the parallel class $0$ to the parallel class $y$, so the conjugate $\overline{t_{1,y}}\, \overline{t_{0,x}}\, \overline{t_{1,y}}^{-1} \in \overline{Q}$ moves each word along its line of class $y$, changing only position $y$. Elements changing different positions commute, and those changing position $y$ commute because $\{t_{0,x}\}$ is abelian. By Lemma~\ref{lem:K}(6), $\overline{Q}$ is abelian; it is transitive on $\mathcal{P}'$, as claimed.

\subsection{Part~(1): monomial rigidity}\label{cp:monomial}

Write $\alpha(x) = \sum_r a_r x^{p^r} + \sum_r b_r x^{2p^r}$ and expand $\alpha(x)^2 \in \mathcal{S}$ modulo $x^q - x$.
\begin{itemize}
  \item If $p \ge 5$, every product of two monomials in $\mathcal{S}$ has exponent $\le 4 p^{e-1} \le q - 1$, with no carries in base $p$. The unique term with exponent $4 p^r$ (base-$p$ digit sum $4$, outside $\mathcal{S}$) has coefficient $b_r^2 = 0$, so $b_r = 0$ for all $r$. Then $\alpha(x)^2 = \sum_r a_r^2 x^{2p^r} + \sum_{r<s} 2 a_r a_s x^{p^r + p^s}$; since $p^r + p^s \notin \{p^j, 2p^j\}$ and $2 \neq 0$, $a_r a_s = 0$ for all $r < s$. With $\alpha(1) = 1$, this forces $\alpha(x) = x^{p^i}$ for some $0 \le i < e$.
  \item If $p = 3$ and $e \ge 2$ (as $q > 3$), base-$3$ digit sums likewise force $\alpha(x) = x^{3^i}$, as follows.
\end{itemize}
For $\alpha(x) = \sum_{r=0}^{e-1} a_r x^{3^r} + \sum_{r=0}^{e-1} b_r x^{2 \cdot 3^r}$ with $\alpha(x)^2 \in \mathcal{S} = \operatorname{span}_{\mathbb{F}_q}\{x^{3^r}, x^{2 \cdot 3^r}\}$:
(1) For $k < l$, $2 \cdot 3^k + 2 \cdot 3^l \le 3^e - 1$ has base-$3$ digit sum $4$, is produced by no other product in $\alpha(x)^2$ and lies outside $\mathcal{S}$, so $2 b_k b_l = 0$ and at most one $b_i \neq 0$.
(2) For $k \neq l$, $3^k + 2 \cdot 3^l \le 3^e - 1$ has digit sum $3$, is produced by no other term and lies outside $\mathcal{S}$, so $a_k b_l = 0$.
(3) If $b_i \neq 0$, then $\alpha(x) = a_i x^{3^i} + b_i x^{2 \cdot 3^i}$, and $\alpha(x)^2$ contains $b_i^2 x^{\operatorname{red}_q(4 \cdot 3^i)}$, where $\operatorname{red}_q(4 \cdot 3^i) = 3^i + 3^{(i+1) \bmod e} \notin \{3^r, 2 \cdot 3^r\}$ (for $e \ge 2$), forcing $b_i^2 = 0$, a contradiction.
(4) Thus all $b_r = 0$, and $2 a_k a_l x^{3^k + 3^l} \notin \mathcal{S}$ forces $\alpha(x) = x^{3^i}$.

\subsection{Part~(1): the coefficient comparison}\label{cp:coeff}

Fix $y \in \mathbb{F}_q$ and compare coefficients of $x^{p^i}$ in the first coordinate of
\[
  L(\varphi(\tilde{\tau}(x,y))) = \varphi(\tilde{\tau}(x^{p^i}, \beta(y))).
\]
On the right the coefficient is $\beta(y)$. On the left, $p^i \not\equiv 2 p^r \pmod{q-1}$ for all $0 \le r < e$ (by parity, since $q - 1$ is even and $p^i, 2p^r < q - 1$ for odd $q > 3$), so only $(xy)^{p^i}$ and $(x y^2)^{p^i}$ contribute, giving $\beta(y) = c_1 y^{p^i} + c_2 y^{2p^i}$. For $k = 3$ the $x y^2$ coordinate is absent, so $c_2 = 0$ and $\beta(1) = 1$ gives $\beta(y) = y^{p^i}$. For $k \ge 4$ the coordinate $x y^2$ is present, so the same argument at $x = 1$ gives $\beta(y) = y^{p^j}$; comparing $y^{p^j} = c_1 y^{p^i} + c_2 y^{2p^i}$ via $p^j \not\equiv 2 p^i \pmod{q-1}$ forces $j = i$, so $\beta(y) = y^{p^i}$.

\subsection{Part~(2): the side-swapping involution}\label{cp:invol}
For even $k$, the map $\phi$ of Lazebnik, Sun and Wang \cite[Section~6.2.3, Proposition~5, p.~125]{LSW17}, recorded again in \cite[Proposition~5]{LW25}, which exchanges the point $(p_1, p_2, p_3, p_4, \dots, p_{k-1}, p_k)$ with the line $[p_1, p_2, p_4, p_3, \dots, p_k, p_{k-1}]$, is an automorphism of $D(k,q)$ interchanging points and lines; it is an involution and exchanges $(0)$ and $[0]$, so it stabilizes $C$. (Erskine \cite[Theorem~7.4 and Section~7.2.5]{Ers17} gives such automorphisms of $CD(k,q)$ for all $k \not\equiv 3 \pmod 4$.) For $k = 4r + 1$ ($r \ge 1$), deletion of the last coordinate is an isomorphism $CD(4r+2, q) \to CD(4r+1, q)$ \cite[Proposition~5.1, p.~278, and Corollary~5.1, p.~282]{LUW96} (also used in the proof of \cite[Theorem~7.4]{Ers17}); it maps points to points and lines to lines, so it transfers $\phi$ to an involution of $CD(4r+1, q)$ exchanging points and lines. Thus $[G : G^+] = 2$ for $k \equiv 0, 1, 2 \pmod 4$.

\subsection{Part~(2): the action of \texorpdfstring{$\pi$}{pi} on \texorpdfstring{$T$}{T}}\label{cp:piT}

Let $k = 4r+3$ and let $\pi$ be a side-swapping automorphism exchanging $(0)$ and $[0]$; it normalizes $K_{e_0} = T \rtimes \Phi$.
\begin{enumerate}
  \item \emph{$P = O_p(K)$ is characteristic in $K$:} any normal $p$-subgroup $R/P \trianglelefteq K/P \cong T \rtimes \Phi$ meets $T$ trivially ($\gcd(|T|, p) = 1$), so $[R/P, T] = 1$; because $\Phi$ acts faithfully on $T$, $C_{T \rtimes \Phi}(T) = T$, forcing $R/P = 1$ (even when $p \mid e$). Hence $\pi$ normalizes $P$.
  \item \emph{Action on $T_1, T_2$:} $\pi$ exchanges the kernels $T_1 = \{m_{a,1}\}$ and $T_2 = \{m_{1,b}\}$ of the actions of $K_{e_0}$ on $\Nb((0))$ and on $\Nb([0])$, and exchanges $P_{[0]} = \{t_{0,x}\}$ with $P_{(0)} = \{t_{1,y}\}$. Conjugation by $\pi$ induces an additive bijection $P_{[0]} \to P_{(0)}$ intertwining $T_1$ and $T_2$, so there exist $s, t \in \{0, \dots, e-1\}$ with $\pi m_{a,1} \pi^{-1} = m_{1, a^{p^s}}$ and $\pi m_{1,b} \pi^{-1} = m_{b^{p^t}, 1}$.
  \item \emph{Equality $s = t$:} by Lemma~\ref{lem:comm}(3)--(4), $\gamma_2(P) = P_2$ and $\gamma_3(P) = [P, P_2] = P_2^{(1)}$ (the length-raising operators $T_{0,x}, T_{1,y}$ map $P_2$ into $P_2^{(1)}$, while $T_{0,x}(e_\eta) = 2x e_0$, $T_{1,y}(e_\eta) = 2y e_1$, $T_{0,x}(e_1) = x(e_{01}+e_{10}) + O(\text{length } 3)$, and $[P_2,P_2] = P_2^{(3)}$ generate all of $P_2^{(1)}$). On the characteristic quotient $\gamma_2(P)/\gamma_3(P) \cong \mathbb{F}_q$ (coordinate $\eta$), $m_{a,b}$ acts as multiplication by $ab$. Conjugation by $\pi$ twists this character by some $p^w$, giving $a^{p^s} b^{p^t} = (ab)^{p^w}$ for all $a, b \in \mathbb{F}_q^*$, whence $s = t = w$.
\end{enumerate}
Writing $u, v$ for $a, b$, this gives $\pi m_{u,v} \pi^{-1} = m_{v^{p^s}, u^{p^s}}$, as used in Part~(2).

\subsection{Part~(2): the center of \texorpdfstring{$P$}{P}}\label{cp:center}
In this step of Part~(2) we determine the center of the shift group $P$ when $k = 4r+3$. Let $k = 4r+3$ and $\gamma_{\max} = (01)^r 0$. Every $\theta_{c, \gamma_{\max}}$ (Appendix~\ref{app:lemma2}) changes only $r_{\gamma_{\max}}$ and $l_{\gamma_{\max}}$. The component invariants \eqref{eq:invar} involve only coordinates of length at most $2r$, so $\theta_{c,\gamma_{\max}}([0]) \in C$, and $\theta_{c,\gamma_{\max}}$ restricts to an element of $P_2$ (Appendix~\ref{app:filt}); it commutes with $t_{0,x}, t_{1,y}$, so it lies in $Z(P)$. Conversely, every $g \in Z(P)$ lies in $P_2$. Write $g = t_{0,a} t_{1,b} z$ with $z \in P_2$, where $a$ and $b$ are the constants $g$ adds to $r_*$ and $l_*$. The subgroup $P_2^{(1)}$ is normal in $P$ (the shifts change coordinates of length $< 1$ only through coordinates of length $< 1$), and by Lemma~\ref{lem:comm}(4) with $d = 0$, $[t, z'] \in P_2^{(1)}$ for every shift $t$ and every $z' \in P_2$; so $P_2/P_2^{(1)}$, identified with $\mathbb{F}_q$ by the $\eta$-coordinate of the image of $[0]$, is central in $P/P_2^{(1)}$. Hence, modulo $P_2^{(1)}$, $[g, t_{1,1}] \equiv [t_{0,a}, t_{1,1}] = \tau(-a, 1)$ and $[g, t_{0,1}] \equiv [t_{1,b}, t_{0,1}] = \tau(-1, b)^{-1}$, whose $\eta$-coordinates are $a$ and $-b$ by Lemma~\ref{lem:comm}(3). If $g$ is central, both vanish, so $a = b = 0$ and $g \in P_2$. Finally, let $g \in Z(P) \cap P_2$. If $g \in P_2^{(d)} \setminus P_2^{(d+1)}$ with $d < 2r + 1$, Lemma~\ref{lem:comm}(4) yields a contradiction:
  \begin{itemize}
    \item $d = 0$ ($v_g = c e_\eta$, $c \neq 0$): $T_{0,x}(v_g) = 2cx e_0 \neq 0$;
    \item $d = 2j - 1 < 2r + 1$ ($1 \le j \le r$): writing the leading shift $c_1 e_{(01)^{j-1}0} + c_2 e_{(10)^{j-1}1}$, $T_{0,x}$ detects $c_2 \neq 0$ via $c_2 x(e_{(01)^j} + e_{(10)^j})$ and $T_{1,y}$ detects $c_1 \neq 0$ in the same way;
    \item $d = 2j \le 2r$ ($1 \le j \le r$): since $4j + 2 < 4r + 3$, $a_{j+1} = 0$ forces $v_g = c(e_{(01)^j} + e_{(10)^j})$ ($c \neq 0$), so $T_{0,x}(v_g) = 2cx e_{(01)^j 0} \neq 0$ (as $2j + 1 \le 2r + 1$ and $2 \neq 0$).
  \end{itemize}

\subsection{The action on \texorpdfstring{$3$}{3}-arcs (Remark~\ref{rem:typo})}\label{cp:arcs}
Since $CD(k,q)$ has no $4$-cycle, its $3$-arcs are the oriented paths of length three. By Lemma~\ref{lem:K}(5) and Part~(1), $G^+ = K$ is transitive on those starting at a line, with stabilizers of order $e$, and likewise on those starting at a point. If $k \not\equiv 3 \pmod 4$, a side-swapping automorphism exchanges the two kinds, so $G$ is transitive on all $3$-arcs with stabilizers of order $e$, and regular exactly when $q$ is prime. If $k \equiv 3 \pmod 4$, then $G = K$ has two orbits on $3$-arcs.

\subsection{Small fields}\label{cp:small}

Theorem~\ref{thm:main} assumes $q$ odd and $q > 3$, and its conclusions fail for some $k$ when $q = 3$ or $q = 4$. At $q = 3$, Erskine's Table~7.1 \cite[p.~105]{Ers17} gives $|\Aut| = 4|K|$ for $CD(3,3)$ and $CD(7,3)$, though the formula holds for the other tabulated $k \le 11$; at $q = 4$, every tabulated order differs from it. Our computation (Table~\ref{tab:finite}) agrees with the rows it covers. For $q = 3$, $CD(3,3) = D(3,3) \cong W_2(3)$ is the Gray graph \cite[paragraph after Theorem~1]{LV02}, \cite{MMW04}, and $|\Aut(CD(3,3))| = |\Aut^+(CD(3,3))| = 1296 = 4|K|$, so part~(1) and the order formula fail. In the proof, the steps that need $q > 3$ are item~4 of Appendix~\ref{cp:A2eq} (the subcase $a \neq 0$, $b^2 \neq ac$, which needs $q - 1 > 2$), the inequality $q^q > q^3$ in Lemma~\ref{lem:aspa}, the base-$3$ rigidity above (which needs $e \ge 2$), and the final inequality of Part~(2); at $q = 3$ the divisibility $(q - 1) \mid (p^d + 1)$ holds ($2 \mid 1 + 1$), so that obstruction disappears. These are failures of the arguments; the computation shows that the conclusion itself fails in these cases. For even $q$, Lemma~\ref{lem:comm} uses $2 \ne 0$ throughout. For $q = 4$, $W_2(4) \cong D(3,4) = CD(3,4)$ is vertex-transitive \cite[Theorem~1(2)]{LV02}, so part~(2) fails for $k = 3$; the computation gives $|\Aut(CD(3,4))| = 18{,}432 = 4|K|$. The components of $D(k,4)$ also have a different size: $D(4,4)$ has $4$ components \cite[Theorem~1(ii)]{LV04}, so $CD(4,4)$ has $64$ points rather than $4^4$, and $|\Aut(CD(4,4))| = 18{,}432$.

\section{Machine checks}\label{app:verif}

\begin{enumerate}
  \item \emph{Lean~4.} The package (Lean~4 core, no external library) defines $D(k,q)$, $CD(k,q)$ and $\Aut(CD(k,q))$, and states the three parts of Theorem~\ref{thm:main} as propositions, none of which Lean proves: for part~(1), \texttt{SidePreservingOrder} (the automorphisms preserving points and lines number $e\,q^{m+1}(q-1)^2$) and \texttt{BasePathRigidity} (such an automorphism fixing the path $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$ vertex by vertex applies one field automorphism to every coordinate), \texttt{KGeneratorsAct} (the shifts $t_{0,x}$, $t_{1,y}$, the scalings $m_{a,b}$ and the field automorphisms, defined explicitly in the coordinates $p_1, \dots, p_k$, are automorphisms of $D(k,q)$ preserving points, lines and $CD(k,q)$) and \texttt{SidePreservingGeneration} (every automorphism of $CD(k,q)$ preserving points and lines is, on $CD(k,q)$, a composition of these generators); the last two together state $G^+ = K$; for part~(2), \texttt{SideSwapCriterion} (an automorphism exchanging points and lines exists if and only if $k \not\equiv 3 \pmod 4$, and then one is an involution); and for part~(3), \texttt{ErskineConjecture}. Build-time tests decide over $\mathbb{F}_7$ that both shifts and a scaling map an edge of $D(13,7)$ to an edge. Over a field structure \texttt{OddFieldGe5} (field axioms with $2 \neq 0$, an element different from any given one, and for each $D \neq 0$ a nonzero $u$ with $u^2 \neq D$), it proves that a vertex has at most one neighbor with a given first coordinate, that $D(k,q)$ and $CD(k,q)$ have no $4$-cycle ($k \ge 2$), and the algebraic step of Lemma~\ref{lem:ha}: for $(a,b,c) \neq 0$, the equation $a y_1 y_2 + c = b(y_1 + y_2)$ has a solution with $y_1 \neq y_2$ if and only if $(a,b) \neq (0,0)$. The passage from this equation to distances in $\Gamma'$ is the written argument of Lemma~\ref{lem:ha}. Table~\ref{tab:lean} lists the arithmetic side lemmas. Every proved declaration uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
  \item \emph{Python.} A script checks, for $34$ pairs $(k, \mathbb{F}_q)$ with $3 \le k \le 12$ and $q \in \{3,5,7,9\}$, the closed forms of $t_{0,x}$ and $t_{1,y}$, the orders of $P_2$, $P_2/[P_2,P_2]$, $Q/[Q,Q]$ and $Q'/[Q',Q']$, and, for $k \equiv 3 \pmod 4$, that the translations $\theta_{c,\gamma_{\max}}$ lie in $P_2$ (sifting each against a computed basis of $P_2$ leaves the identity map on points and on lines) and commute with the generators of $P$, so they lie in $Z(P)$ (the reverse inclusion, shown in Part~(2), is not computed). It also checks the monomial rigidity exponents, the complement of $\bigcup_{y_1 \ne y_2}(V_{y_1}+V_{y_2})$ for the ten odd prime powers $5 \le q \le 27$, and finite ranges of the arithmetic used in Appendix~\ref{app:cases}.
  \item \emph{C++.} An independent program builds $CD(k,q)$ from the defining equations and counts exactly the automorphisms fixing an oriented $3$-path starting at a line ($\mathrm{fwd}$) and those reversing it ($\mathrm{rev}$). The shifts and scalings are transitive on such paths for every $q$ (the proof of Lemma~\ref{lem:K}(5) does not use that $q$ is odd), so $|\Aut^+| = \mathrm{fwd} \cdot |\mathcal{L}|\, q (q-1)^2$ and $|\Aut| = (\mathrm{fwd} + \mathrm{rev}) \cdot |\mathcal{L}|\, q (q-1)^2$. It treats the $21$ pairs of Table~\ref{tab:finite}: the $16$ rows of Erskine's Table~7.1 \cite[p.~105]{Ers17} with odd $q > 3$, $CD(7,5)$, which is not in Erskine's table, and the four small-field examples $(3,3)$, $(7,3)$, $(3,4)$ and $(4,4)$, which are rows of Table~7.1. For each of the $20$ computed pairs that are rows of Table~7.1, the computed order equals the printed one. The other $15$ rows of Table~7.1 (with $q = 3$, $4$, $8$ or $16$, for example $CD(5,3)$, $CD(11,3)$ and $CD(3,8)$) were not recomputed.
\end{enumerate}
Both programs also run planted corruptions, which they reject. The commands are in the bundle's README.

The six statements of Theorem~\ref{thm:main} are made in \texttt{GraphDef} and restated in \texttt{Challenge}. Table~\ref{tab:finite} gives the exact counts computed by the C++ program.

\begin{table}[ht]
\centering
\footnotesize
\caption{Declarations in the Lean~4 package; the proved ones use only Lean's standard axioms. The field structure \texttt{OddFieldGe5} is described in Appendix~\ref{app:verif}, item~1.}\label{tab:lean}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Module & Declaration & Content \\
\midrule
\texttt{GraphDef} & \texttt{SidePreservingOrder} & Statement of Theorem~\ref{thm:main}(1), order (not proved) \\
\texttt{GraphDef} & \texttt{BasePathRigidity} & Statement of Theorem~\ref{thm:main}(1), base-path stabilizer (not proved) \\
\texttt{GraphDef} & \texttt{KGeneratorsAct} & Statement of Theorem~\ref{thm:main}(1): shifts, scalings and field automorphisms act on $CD(k,q)$ (not proved) \\
\texttt{GraphDef} & \texttt{SidePreservingGeneration} & Statement of Theorem~\ref{thm:main}(1): they generate $G^+$ (not proved) \\
\texttt{GraphDef} & \texttt{SideSwapCriterion} & Statement of Theorem~\ref{thm:main}(2) (not proved) \\
\texttt{GraphDef} & \texttt{ErskineConjecture} & Statement of Theorem~\ref{thm:main}(3) (not proved) \\
\texttt{GraphDef} & \texttt{dkq\_unique\_line}, \texttt{dkq\_unique\_point} & At most one neighbor with a given first coordinate \\
\texttt{GraphDef} & \texttt{dkq\_c4\_free}, \texttt{cd\_c4\_free} & No $4$-cycle in $D(k,q)$ and $CD(k,q)$ ($k \ge 2$) \\
\texttt{ErskineCore} & \texttt{burnside\_fixed\_point\_divisibility} & Divisibility step of Lemma~\ref{lem:burnside} \\
\texttt{ErskineCore} & \texttt{w2q\_distance6\_characterization} & For $(a,b,c) \ne 0$: $a y_1 y_2 + c = b(y_1+y_2)$, $y_1 \ne y_2$, solvable iff $(a,b) \ne 0$ \\
\texttt{ErskineCore} & \texttt{not\_dvd\_choose\_pred\_pow} & Lucas step for case~(a) of Proposition~\ref{clm:guralnick} \\
\texttt{ErskineCore} & \texttt{div\_prime\_power\_quotient\_impossible} & Lifting-the-exponent step for case~(b) \\
\texttt{ErskineCore} & \texttt{hamming\_dimension\_contradiction} & $q^3 < q^q$ for $q > 3$ in Lemma~\ref{lem:aspa} \\
\texttt{ErskineCore} & \texttt{monomial\_no\_double\_collision} & $p^i \not\equiv 2 p^r \pmod{q-1}$ in Part~(1) \\
\texttt{ErskineCore} & \texttt{two\_distinct\_pows\_ne\_double} & Base-$p$ ($p \ge 5$) distinct-power step in Part~(1) \\
\texttt{ErskineCore} & \texttt{digitSum\_four\_pow} & Base-$p$ ($p \ge 5$) digit-sum-$4$ step in Part~(1) \\
\texttt{ErskineCore} & \texttt{base3\_*} (four lemmas) & Base-$3$ ($e \ge 2$) digit-sum steps (Appendix~\ref{cp:monomial}) \\
\texttt{ErskineCore} & \texttt{no\_polarity\_congruence} & $(q-1) \nmid (p^d + 1)$ in Part~(2) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\caption{Exact counts from the C++ program: $\mathrm{fwd}$ automorphisms fix the oriented path $[1,0,\dots,0] \sim (0) \sim [0] \sim (1,0,\dots,0)$ vertex by vertex and $\mathrm{rev}$ map it to its reverse; $|\Aut| = (\mathrm{fwd} + \mathrm{rev})\,(|V|/2)\, q (q-1)^2$. Every row except $CD(7,5)$ is a row of Erskine's Table~7.1 \cite[p.~105]{Ers17}, and each of these $20$ orders agrees with the printed one; Table~7.1 has $15$ further rows, not recomputed. The last four rows lie outside the hypotheses of Theorem~\ref{thm:main}.}\label{tab:finite}
\begin{tabular}{@{}lrrrr@{\qquad}lrrrr@{}}
\toprule
Graph & $|V|$ & fwd & rev & $|\Aut|$ & Graph & $|V|$ & fwd & rev & $|\Aut|$ \\
\midrule
$CD(3,5)$ & 250 & 1 & 0 & 10{,}000 & $CD(3,11)$ & 2{,}662 & 1 & 0 & 1{,}464{,}100 \\
$CD(4,5)$ & 1{,}250 & 1 & 1 & 100{,}000 & $CD(4,11)$ & 29{,}282 & 1 & 1 & 32{,}210{,}200 \\
$CD(5,5)$ & 6{,}250 & 1 & 1 & 500{,}000 & $CD(3,13)$ & 4{,}394 & 1 & 0 & 4{,}112{,}784 \\
$CD(6,5)$ & 6{,}250 & 1 & 1 & 500{,}000 & $CD(4,13)$ & 57{,}122 & 1 & 1 & 106{,}932{,}384 \\
$CD(7,5)$ & 31{,}250 & 1 & 0 & 1{,}250{,}000 & $CD(3,17)$ & 9{,}826 & 1 & 0 & 21{,}381{,}376 \\
$CD(3,7)$ & 686 & 1 & 0 & 86{,}436 & $CD(3,19)$ & 13{,}718 & 1 & 0 & 42{,}224{,}004 \\
$CD(4,7)$ & 4{,}802 & 1 & 1 & 1{,}210{,}104 & $CD(3,9)$ & 1{,}458 & 2 & 0 & 839{,}808 \\
$CD(5,7)$ & 33{,}614 & 1 & 1 & 8{,}470{,}728 & $CD(4,9)$ & 13{,}122 & 2 & 2 & 15{,}116{,}544 \\
$CD(6,7)$ & 33{,}614 & 1 & 1 & 8{,}470{,}728 & $CD(3,3)$ & 54 & 4 & 0 & 1{,}296 \\
 & & & & & $CD(7,3)$ & 1{,}458 & 4 & 0 & 34{,}992 \\
 & & & & & $CD(3,4)$ & 128 & 4 & 4 & 18{,}432 \\
 & & & & & $CD(4,4)$ & 128 & 4 & 4 & 18{,}432 \\
\bottomrule
\end{tabular}
\end{table}

\end{appendices}

\end{document}